\documentclass[11pt]{article}
\usepackage{qrs-paper}
\usepackage{longtable,booktabs,array,calc}
\usepackage{fancyvrb,xurl,mathrsfs}
\usepackage{tikz}

\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\allowdisplaybreaks[2]
\definecolor{accent}{RGB}{8,100,100}
\definecolor{light}{RGB}{230,244,243}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\diagram}[2]{\par\smallskip\noindent{\small\textbf{Figure #1.} #2\par}\smallskip}
\newcommand{\kicker}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\partlink}[2]{\hyperlink{proof#1}{#2}}
\hypersetup{pdftitle={The exact Erdős–Rényi colourability threshold from a single fixed-point branch},pdfauthor={CHAN TIN PING},bookmarksopen=true,bookmarksnumbered=true}
\title{The exact Erdős--Rényi colourability threshold\\from a single fixed-point branch}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and contributed to its conceptual framework, particularly the reformulation of random systems and the formulation of queries at appropriate levels of precision. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, performed computational checks, formalized the results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .75em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\begin{abstract}
For every sufficiently large fixed \(k\), we prove that the variational upper bound of Ayre, Coja-Oghlan and Greenhill is the exact \(k\)-colourability threshold of the Erdős--Rényi graph \(G(n,d/n)\). A single contracting branch of probability laws determines the threshold. Its score has a unique zero, and finite iterations with Poisson truncation approximate the zero to arbitrary precision. Below it the graph is \(k\)-colourable with high probability, and above it the graph is not. The same strict sides hold at fixed edge count. To prove the lower side, we condition two warning assignments on their entire common neighbourhood tree and bound the errors in the second moment in proportion to their conditional information. The threshold conclusions have a Lean~4 formalization.
\end{abstract}
\kicker{THE QUESTION}
Each edge forbids its two endpoints from receiving the same colour. In \(G(n,d/n)\) every pair of vertices is joined independently with probability \(d/n\), so a vertex has about \(d\) neighbours on average. For a palette of \(k\) colours, how large can \(d\) become before a typical graph runs out of proper colourings?

Even a very short interval of uncertainty matters. Fix \(d\) inside it and let the number \(n\) of vertices grow. An error that tends to zero as \(k\) grows can still leave the answer undecided at this \emph{fixed} \(k\). We give a rule for every \(d\) strictly on either side of the transition. At sufficiently large fixed \(d\) it also determines the chromatic number, the least palette size, except at the transition points themselves.

\lead{What has to be proved.}
A known test assigns a score to every distribution of local messages. A single negative score rules out a colouring~\cite{ERACG}. How can we produce a colouring when the test finds no such obstruction? First we identify the only fixed-point branch that can minimize the score below zero near the transition. Then we count local message assignments that give a colouring after very few edge deletions. A transfer to slightly lower density removes the need for deletions.

\lead{The main difficulty.}
A large average count could come from rare graphs with many assignments. To control its second moment we put two assignments on the \emph{same} graph. Their local statistics can agree simply because they see the same irregular tree of neighbours. We first fix this tree, then measure how much one assignment tells us about the other. The error bounds shrink with this remaining dependence. This is what allows the argument to reach arbitrarily close to the transition.

\clearpage
\kicker{HOW A LOCAL MESSAGE LEADS TO A THRESHOLD}
\lead{A warning leaves out its recipient.}
A neighbour may report a forced colour, which forbids that colour here, or send a wildcard \(*\), which forbids nothing. To send a message along an edge, ignore the incoming message on that edge. Report the only colour left, if unique, and a wildcard if several remain. A full set of incoming messages that leaves no colour is invalid.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small},
 circ/.style={draw=accent,fill=light,circle,minimum size=7mm,inner sep=1pt}]
\foreach \x/\b/\out/\descr in {0/1/*/{two choices},6.6/2/3/{one choice}}{
\begin{scope}[xshift=\x cm]
\node[circ] (a) at (0,.55) {1};\node[circ] (b) at (0,-.55) {\b};
\node[circ,fill=white] (v) at (1.8,0) {\(v\)};
\node[circ,fill=white] (w) at (4.3,0) {\(w\)};
\draw[->,thick,linkink] (a)--(v);\draw[->,thick,linkink] (b)--(v);
\draw[->,very thick,accent] (v)--node[above]{\(\out\)}node[below,font=\footnotesize]{\descr}(w);
\end{scope}}
\end{tikzpicture}
\end{center}
\diagram{1}{Three colours illustrate the update. Two warnings of colour 1 leave 2 and 3 available. Warnings of colours 1 and 2 force 3. Neither calculation uses a reply from \(w\).}
\lead{Why keep a distribution?}
Let \(u_i\) be the wildcard probability at input \(i\); otherwise its colour is uniform. With three independent inputs and three colours, failure requires three hard colours, all distinct. Its probability is \((2/9)\prod_i(1-u_i)\). Compare two ways to give each input mean wildcard probability \(1/2\). If every \(u_i=1/2\), the log probability of validity is \(\log(35/36)\). If the \(u_i\) are independently 0 or 1 with equal chances, the mean log probability is \(\tfrac18\log(7/9)\). These differ. The three-colour example illustrates the statistic only.

\lead{Which score crosses zero?}
Compute each outgoing wildcard probability conditional on at least one colour remaining. Its distribution is obtained by repeating the update on a tree with a Poisson number of inputs. Start with no wildcards. In the relevant density interval the limit gives a score \(S_k(d)\), namely the mean log probability of validity at a vertex with an edge correction. The all-wildcard distribution always scores zero.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
\draw[->,gray] (0,0)--(10,0) node[right]{\(d\)};
\draw[->,gray] (0,-1.1)--(0,1.13) node[above]{score};
\draw[thick,accent] (.3,.95)--(4.9,0)--(9.5,-.95);
\draw[very thick,linkink,densely dashed] (.3,0)--(4.9,0)--(9.5,-.95);
\fill[linkink] (4.9,0) circle (2pt) node[above right]{\(d_k^*\)};
\node[accent] at (2.35,.93) {\(S_k(d)\)};
\node[linkink] at (2.35,-.45){minimum \(=0\)};
\node[linkink] at (7.5,-1.03){minimum \(=S_k(d)\)};
\end{tikzpicture}
\end{center}
\diagram{2}{Schematic in the window of (3). The branch score crosses zero once. The minimum over all laws vanishes throughout the left side. The lower bound has to work even as the positive branch score becomes arbitrarily small.}
\clearpage
\section*{What was known and what changes here}
For each fixed \(k\ge3\), Achlioptas and Friedgut~\cite{ERAF} proved sharpness about a sequence of locations. Aronow and Lopatto~\cite{ERAL} and Carenini~\cite{ERCar} proved convergence of that sequence. Achlioptas and Naor~\cite{ERAN} identified two possible values of the chromatic number for fixed average degree. Coja-Oghlan and Vilenchik~\cite{ERCV} identified a single value on a set of average degrees of asymptotic density one. Their lower bound and Coja-Oghlan's upper bound~\cite{ERCO} leave a gap of \(2\log 2-1+o_k(1)\) in average degree.

The cavity calculation of Mulet et al.~\cite[eqs.~(6), (7), (9)]{ERMPWZ} gives the recursion and score below after the change of variables \(\eta=(1-u)/k\). It predicts the transition at zero complexity. Krzakala, Pagnani and Weigt~\cite[eq.~(50)]{ERKPW} predicted \((2k-1)\log k-1+o_k(1)\). Zdeborov\'a and Krzakala~\cite{ERZK} distinguished this transition from condensation. Ayre, Coja-Oghlan and Greenhill~\cite[Theorem~1.3]{ERACG} proved the variational upper bound in (5). Using Panchenko's Potts formula~\cite{ERPotts}, Liu~\cite[Theorem~1.2 and Appendix~B]{ERLiu} characterized the threshold through the limiting minimum number of monochromatic edges per vertex and gave a computable variational description using hierarchies of arbitrary finite depth. Here we prove that for sufficiently large fixed \(k\) the simpler bound (5) is attained and equals the unique zero on the small-mean branch.

\lead{Reading the proof.}
Section 1 states the threshold and the one-point consequence. Section 2 reduces the optimization to one branch. Section 3 gives the lower bound, with the detailed estimates in the proof supplement. In particular \hyperref[aux2-precise-remaining-central-inequality]{ER II, formula (8)} isolates the information inequality. ER III shows why it suffices. ER IV--VI prove it. A reader interested in computing the threshold can go from §1 directly to \hyperref[aux1-contraction-the-derivative-and-the-crossing]{ER I, §4}.

\lead{Conventions.}
An event holds with high probability (whp) if its probability tends to one as \(n\to\infty\) with all other parameters fixed. All graphs in the statements are simple and labelled. Pairings with loops and repeated edges appear only as intermediate models. The symbol \(\delta_x\) denotes unit mass at \(x\), and \(\mathcal L\) denotes probability law. Each of the \(k\) colours is called a hard letter to distinguish it from the wildcard. The mean of a law on \([0,1]\) is its mean wildcard probability.

\lead{Formalization.}
The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/er/ERThreshold.lean}{Lean theorem} covers the strict sides, including the fixed-edge model. The proof route and the scope of this verification are described at the end of §3.

\clearpage
\section{Threshold and one-point consequence}\label{threshold-and-one-point-consequence}

For a list \(\mathbf u=(u_1,\ldots,u_j)\) in \([0,1]\), draw independent letters, with letter \(i\) a wildcard with probability \(u_i\) and otherwise a uniformly random one of the \(k\) colours. Let \(M\) be the number of colours not drawn. Put \[
 Z(\mathbf u)=\Pr(M\ge1),\qquad
 \beta(\mathbf u)=\frac{\Pr(M\ge2)}{Z(\mathbf u)},\qquad
 q(u,v)=1-\frac{(1-u)(1-v)}{k}.
 \tag{1}
\] In particular \(\beta(\varnothing)=1\). If \(D\sim{\rm Poisson}(d)\) and \(U_1,U_2,\ldots\) are independent with common law \(P\) and independent of \(D\), write \[
 T_dP=\mathcal L(\beta(U_1,\ldots,U_D)),\qquad
 \Phi_d(P)=\mathbb E\log Z(U_1,\ldots,U_D)
          -\frac d2 \mathbb E\log q(U_1,U_2).
 \tag{2}
\] Use natural logarithms. For \(d\in[(2k-1)\log k-2,(2k-1)\log k]\) define \[
 P_d=\lim_{t\to\infty}T_d^t\delta_0,\qquad S_k(d)=\Phi_d(P_d).
 \tag{3}
\]

\textbf{Theorem.} For every sufficiently large \(k\), the limit in (3) exists and is the unique fixed point with mean \(\le1/(k-1)\). The function \(S_k\) has a unique zero \(d_k^*\) in this interval. For every fixed real \(d\ge0\) with \(d\ne d_k^*\), \[
 \boxed{\quad
 \lim_{n\to\infty}\Pr\big(\chi(G(n,d/n))\le k\big)
  =\begin{cases}1& d<d_k^*,\\0& d>d_k^* .\end{cases}
 \quad} \tag{4}
\] The zero is exactly the variational upper criterion of \href{https://arxiv.org/pdf/1812.09691\#page=3}{Ayre, Coja-Oghlan and Greenhill (ACG), (1.9)--(1.10)}: \[
 d_k^*=\inf\big\{d>0:\min_{P\in\mathcal P([0,1])}\Phi_d(P)<0\big\}.
 \tag{5}
\] There is no restriction to finitely supported laws. The criterion and the \textbf{noncolourability} direction are due to ACG (Theorem 1.3); our claims concern the evaluation of (5) and the matching \textbf{colourability} direction.

Here is the one-point consequence. The intervals in (3) are disjoint and ordered for large \(k\). Therefore at every sufficiently large fixed \(d\) other than one of the \(d_k^*\), the chromatic number equals the unique integer \(k\) for which \(d_{k-1}^*<d<d_k^*\) with probability tending to one. At \(d=d_k^*\) the argument gives only \(\chi\in\{k,k+1\}\) whp. No limit law at equality, explicit numerical starting \(k\), assertion for \(k=3\), or result for \(k\) growing with \(n\) is claimed. The same strict-side conclusions hold in \(G(n,\lfloor dn/2\rfloor)\).

For the fixed-size comparison, let \(a_j\) denote the fraction of colourable \(j\)-edge graphs. \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Slice.lean}{Double counting} nested edge sets gives \(a_j\ge a_\ell\) when \(j\le\ell\). Under independent edge trials the mean of \(a_M\), with \(M\) the random number of edges, is exactly the binomial colourability probability. For a graph with edge probability \(b/n\) we have \(\mathbb E M=b(n-1)/2\) and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Variance.lean}{variance} at most \(bn/2\). If \(b\ge d+4\gamma\) with fixed \(\gamma>0\), the mean exceeds \(\lfloor dn/2\rfloor\) by at least \(\gamma n\) for all sufficiently large \(n\). Thus the binomial probability at \(b\) is at most the fixed-size probability at \(d\) plus \(b/(\gamma^2 n)\). If \(b\le d-4\gamma\) the same \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/FixedLaw.lean}{comparison} holds in the other direction. Take \(b\) strictly between the target density and the threshold.

\section{Why the value is a single computable root}\label{why-the-value-is-a-single-computable-root}

The key identity compares a vertex with and without one extra input. It makes the same edge factor appear twice, once by adding a neighbour and once in the correction for counting an edge from both ends. This turns a variation of the score into a squared distance.

\hyperlink{proof1}{ER I} proves that adding an input multiplies \(Z\) by \(q(\beta(\mathbf u),v)\). For \(d>0\), put \(K=-\log q\). The right derivative of \(\Phi_d((1-t)P+tT_dP)\) at \(t=0\) is \(-d\|T_dP-P\|_K^2\), strictly negative unless the laws coincide. Hence minimizers are fixed points. The minimum over all distributions is nonincreasing in \(d\). In the stated interval fixed points outside the small-mean ball are either the all-wildcard law of rate zero or have positive rate; in that ball \(T_d\) has Wasserstein contraction constant \(O(\log k/k)\). The result is \[
 \begin{gathered}\min_P\Phi_d(P)=\min(0,S_k(d)),\qquad
 S_k'(d)=\tfrac12\mathbb E_{P_d^{\otimes2}}\log q(U,V)<0,\qquad
 \\ S_k(d)=\frac{(2k-1)\log k-d-1}{2(k-1)}
          +O\!\left(\frac{\log k}{k^2}\right).\end{gathered}
 \tag{6}
\] The last estimate brackets the zero, not its definition. \hyperref[aux1-contraction-the-derivative-and-the-crossing]{ER I, §4} bounds the error from both finite iteration and Poisson truncation. Equations (3)--(6) retain \textbf{all} orders at each admissible fixed \(k\). In particular it would not suffice to replace \(P_d\) in (3) by its mean.

\section{From the positive score to a colouring}\label{proof-of-the-lower-side-and-dependencies}

Fix \(d\) strictly below the zero but in the interval, so \(S=S_k(d)>0\). We first prove success at every strictly smaller average degree. A warning at a socket reports the unique missing colour among the \emph{other} incoming hard colours, or a wildcard when more than one is missing. The full word must have at least one missing colour. This is a local graph constraint, requiring no continuous scalar labels on finite graphs.

An edge joins two half-edges, which we call sockets. A word is the ordered list of incoming letters at the sockets of a vertex. Its centre is the missing colour if unique and a wildcard otherwise. A port records the outgoing and incoming letters at one socket, in that order. The star consists of the word and the outputs it determines.

\lead{Why mutual information enters.}
Count assignments with prescribed local frequencies. Choosing stars contributes their entropy per vertex. Matching opposite ports subtracts their entropy per edge, with \(d/2\) edges per vertex on average. All entropies here condition on the unmarked tree. Passing from independent copies to a coupling with the same marginals reduces the joint star entropy by the mutual information \(I_v\) and the joint port entropy by \(I_e\). The second reduction is in a term that was subtracted. This accounts for the opposite signs in (7).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Conditional enumeration.} \hyperlink{proof2}{ER II} constructs the reference warning law \(Q\) by gluing the conditional stars given the whole unmarked ordered Poisson tree. It uses finite half-tree histories and rational profiles in ordinary pairings to attain the first exponent \(S\). For a coupling with the prescribed single laws, the second exponent is at most \(2S+\mathcal F\), where \[
   \mathcal F=\frac d2\,\mathbb E_{\rm edge} I_e-\mathbb E_{\rm root} I_v.
   \tag{7}
  \] These are mutual informations of the two port or star variables \textbf{conditional on the entire unmarked tree}. Annealing the environment before taking entropy is not justified at the accuracy required here. ER II (8) asks for \(\mathcal F\le0\) when the maximum \emph{globally averaged} pair probability of two specified hard centre colours is at most \(\eta/(k-1)\).
\item
  \textbf{All other overlaps.} \hyperlink{proof3}{ER III} retains the first exponent after excluding large supported rearrangements. Each retained assignment extends to colourings with \(o(n)\) conflicts and only subexponential reverse multiplicity per extension. The mixed region has an exponential gap using the residual list entropy and the row bounds in \partlink{3}{ER III, §5}, with the Poisson correction in \hyperlink{proof8}{Appendix A}. For the near region, any extensive rearrangement needs an atypically dense uncoloured set. Cauchy against the \textbf{unknown second moment itself} pays for its multiplicity. This works without a uniform lower bound on the mass of a history class.
\item
  \textbf{Extreme degrees, no additive loss.} \hyperlink{proof4}{ER IV} encloses exceptional environments in finite separated tree components. Within each, information available after paying the internal edges controls a positive fraction of all exit information. The proof uses conditional port contraction along a path, with a separate two-step bound to avoid a branching loss. This is why an arbitrarily small positive mass of exceptional trees need not be discarded.
\item
  \textbf{Global information budget.} \hyperlink{proof5}{ER V} pays for the centre marginal and row errors on the remaining bulk and boundary. A \hyperlink{proof7}{two-sided reveal of the tree} turns the global overlap bound into the needed average estimate. The resulting inequality ER V (19) leaves a conditional product-test normalizer. The same estimates specialize to the \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/WARNING-LOW.md}{regular case} without using either graph threshold as an input.
\item
  \textbf{Local expansion.} \hyperlink{proof6}{ER VI} handles heterogeneous rows, including activation by the exceptional parent socket. Removing an input changes the centre only if its hard letter occurs just once. We expand in these singleton positions. When both copies mark the same site, we sum over that shared index only once. The product test is normalized at independence, and its linear term cancels after averaging. Bounding the remainder and the exceptional rows gives an integrated log normalizer at most \(A/8+o(\mathcal D)\) in the notation of ER V (4). Here \(A\) is the integrated mutual information of the two centres in the bulk. The total \(\mathcal D\) adds nonnegative costs for the boundary and for changes in the port laws. This proves precisely \textbf{ER II (8)}. A bare additive error tending to zero as \(k\to\infty\) would not establish (4).
\end{enumerate}

Consequently the pruned count \(Z'_n\) of ER III has \(\mathbb E Z'_n=\exp(nS+o(n))\) and second moment \(M_n\) satisfying \[
 M_n\le\exp(2nS+o(n))+\exp(o(n))\sqrt{M_n}.
 \tag{8}
\] Since \(S>0\), this implies \(M_n\le\exp(2nS+o(n))\), and success with probability \(\exp(-o(n))\) by the second-moment inequality.

\lead{From few conflicts to no conflicts.}
Let \(N_n\) be the total number of sockets in the degree histogram of ER II (7). The moments above were conditional on this histogram. Take \(m_n=N_n/2=dn/2+o(n)\) independent ordered pairs of uniform vertices. Let \(V\) be the minimum number of monochromatic edges over all assignments of \(k\) colours, counting multiplicities and loops. By (8) and the histogram cost, for some \(b_n=o(n)\) we have \(\Pr(V\le b_n)\ge\exp(-o(n))\). Changing one pair changes \(V\) by at most one. If \(\mathbb E V\ge\epsilon n\) along a subsequence for fixed \(\epsilon>0\), bounded differences would give
\[
 \Pr(V\le b_n)\le \exp\{-2(\mathbb E V-b_n)^2/m_n\}
              \le \exp(-\Omega_\epsilon(n))
\]
there. Thus \(\mathbb E V=o(n)\).

The expected number of loops and excess copies is \(O(m_n/n+m_n^2/n^2)=O(1)\). Remove these and adjust the number of distinct edges to \(\lfloor dn/2\rfloor\) by uniform addition or deletion. Conditional on their number, the original distinct non-loop edges form a uniform set by symmetry among unordered pairs. The adjusted graph is uniform as well. The expected cost of all changes is \(o(n)\), so its expected minimum number of monochromatic edges divided by \(n\) tends to zero.

By Liu~\cite[Theorem~1.2]{ERLiu}, the supremum of the average degrees with zero limiting conflict density is the colourability threshold in both \(G(n,\lfloor dn/2\rfloor)\) and \(G(n,d/n)\), with the same \(d\) as here. The working \(d\) is therefore at most that threshold. Every fixed density strictly below the working \(d\) gives colourability with high probability. For any desired density below \(d_k^*\), choose the working \(d\) above it and below \(d_k^*\) inside (3). This proves the lower side of (4). The upper side follows from (5), (6), monotonicity and ACG~\cite[Theorem~1.3]{ERACG}. \(\square\)

\lead{Alternative transfer.}
The repository gives another route via \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/PROBES.md}{adaptive colour queries} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/DELETION.md}{discrete deletion}. This approach adapts a method for random satisfiability developed for \(3\)-SAT by OpenAI~\cite[Lemma~4.1 and Proposition~4.6]{EROAI} and extended to \(K\)-SAT by Panchenko~\cite[Sections~5--6]{ERPSAT}. In colouring the same neighbours test all colours, so the query treats the tests jointly. The separate \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/WINDOW-TRANSFER.md}{container version} uses Campos and Samotij~\cite[Theorem~A]{ERCS}.

\subsection{Formal statement and proof route}
The Lean~4.34.1 theorem \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/er/ERThreshold.lean}{\texttt{er\_threshold\_location}} gives both strict sides, the fixed-edge version and the chromatic-number consequences. The formal argument obtains near-colourings by a relative-entropy calculation on actual words and supplies its own transfer. The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/PairCounts.lean}{pairing} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Counts.lean}{counting} interfaces state conditional implications. Their moment hypotheses are not additional assumptions of the final theorem. The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/VERIFICATION.md}{statement index} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/er/PORTABLE-REPLAY.md}{replay instructions} distinguish the formal statements from the intermediate arguments printed here.

\clearpage
\phantomsection\clearpage
\tableofcontents
\bigskip

\lead{Numbering.} In the proof supplement, formula and subsection numbers restart in each chapter. An unqualified reference there is local to the chapter. References to the main text say so explicitly. Blue links lead to the corresponding chapter, publication or versioned source.
\pagestyle{myheadings}
\clearpage
\phantomsection\hypertarget{proof1}{}
\addcontentsline{toc}{section}{ER I. Eliminating the distributional optimization in the ACG bound}
\markright{\small\sffamily\color{linkink}ER I / The optimizing branch}
\kicker{PROOF SUPPLEMENT}
\section*{ER I. Eliminating the distributional optimization in the ACG bound}\label{aux1-er-i.-eliminating-the-distributional-optimization-in-the-acg-bound}

This chapter evaluates the upper criterion. The proof of colourability uses ER II--VI. The descent identity below holds for every \(k\ge3\), with no restriction on the support of the law.

References: \href{https://arxiv.org/pdf/1812.09691}{Ayre, Coja-Oghlan and Greenhill (ACG), equations (1.9)--(1.10) and Theorem 1.3}; for the early prediction see Mulet et al.~\cite{ERMPWZ} and the \href{https://arxiv.org/abs/cond-mat/0403725}{2004 analysis of Krzakala, Pagnani and Weigt}. Here \(d\) is the \textbf{real average degree} of \(G(n,d/n)\); the limit \(n\to\infty\) precedes any \(k\)-asymptotics.

\subsection*{1. Statement}\label{aux1-statement}

Write \(m=k-1\), \(L=\log m\), and let \(P\) be a probability law on \([0,1]\). For a finite list \(\mathbf u=(u_1,\ldots,u_j)\), sample independent letters \(Y_i\) with wildcard probability \(u_i\) and probability \((1-u_i)/k\) of each hard colour. Write \(M\) for the number of missing hard colours and put \[
 \begin{gathered} Z(\mathbf u)=\Pr(M\ge1),\qquad
 Y(\mathbf u)=\Pr(M\ge2),\qquad
 \\ \beta(\mathbf u)=Y(\mathbf u)/Z(\mathbf u),\qquad
 q(u,v)=1-\frac{(1-u)(1-v)}k.\end{gathered}\tag{1}
\] The empty list has \(Z=Y=1\). All denominators are positive since \(Z\ge(1-1/k)^j\). Use independent \(D\sim{\rm Po}(d)\) and \(U_1,U_2,\ldots\sim P\), and define \[
 T_dP=\mathcal L(\beta(U_1,\ldots,U_D)),\qquad
 \Phi_d(P)=\mathbb E\log Z(U_1,\ldots,U_D)
                -\frac d2\mathbb E\log q(U_1,U_2).
 \tag{2}
\] By inclusion-exclusion the latter is exactly ACG (1.9). The allowed measures in ACG §1.3 are all probability distributions on \([0,1]\), so every segment in (7) below is admissible. Set \(\phi(d)=\min_P\Phi_d(P)\), \(d_k^*=\inf\{d>0:\phi(d)<0\}\).

\textbf{Theorem.} For every \(k\ge3\) and \(d>0\), every minimizing law is a fixed point of \(T_d\). For all sufficiently large \(k\), throughout \[
 d=(2k-1)\log k-c,\qquad 0\le c\le2,
 \tag{3}
\] \(T_d\) maps the laws with mean at most \(1/m\) into themselves and is strictly contractive there in \(W_1\), with constant \(O(L/m)\). Denote its unique fixed point on that set by \(P_d\). Then \[
 \begin{aligned}
 \phi(d)&=\min(0,S(d)),& S(d)&=\Phi_d(P_d),\\
 S'(d)&=\tfrac12\mathbb E_{P_d\otimes P_d}\log q(U,V)<0,&
 S(d)&=\frac{c-1}{2m}+O(L/m^2).
 \end{aligned} \tag{4}
\] In particular \(d_k^*\) is exactly the unique zero of \(S\) in (3), not just bounded above by it. For \(d>d_k^*\) the published ACG theorem excludes \(k\) colours whp. For \(d<d_k^*\) the proof of colourability is given in §3 of the main text using ER II--VI.

\subsection*{2. Variational descent}\label{aux1-variational-descent}

The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/FIRST-VARIATION.md}{exact finite difference argument} gives a Lean-checked alternative for the fixed-point conclusion of this section. It requires only the first moment of the Poisson degree.

The key identity is \[
 Z(\mathbf u,v)=Z(\mathbf u)\,q(\beta(\mathbf u),v).
 \tag{5}
\] Indeed a valid list becomes invalid precisely if it is missing a unique colour and the new letter supplies it. This also shows the effect on the logarithm of adding any single letter is uniformly bounded.

Put \(K=-\log q\). On signed measures of mass zero, \[
 \|\Delta\|_K^2=\iint K(u,v)\,d\Delta(u)\,d\Delta(v)
 =\sum_{\ell\ge1}\frac1{\ell k^\ell}
          \left(\int(1-u)^\ell\,d\Delta(u)\right)^2.
 \tag{6}
\] This is strictly positive unless \(\Delta=0\), by polynomial approximation. The minimum defining \(\phi\) exists by weak continuity on a compact set: the integrands are continuous at each finite degree and \(|\log Z|\le D|\log(1-1/k)|\) gives uniform integrability. For any two laws \(P,Q\), differentiation of the product measures in the Poisson sum and removal of one distinguished entry give \[
 \frac{d}{dt}\Phi_d(P+t(Q-P))\bigg|_{t=0}
 =-d\iint K(u,v)\,d(T_dP-P)(u)\,d(Q-P)(v).
 \tag{7}
\] In the vertex term the remaining list is again Poisson by size bias, and the constant \(\log Z(\mathbf u)\) in (5) integrates to zero. The derivative is justified e.g.~by the Poisson second moment. In particular \textbf{\(Q=T_dP\) gives descent \(-d\|T_dP-P\|_K^2\)}. This proves the first assertion.

The function \(\phi\) is nonincreasing on \([0,\infty)\). At fixed \(P\) the Poisson derivative and (5) give \[
 \partial_d\Phi_d(P)
   =\iint\log q\,d(T_dP)\,dP-\tfrac12\iint\log q\,dP\,dP .
 \tag{8}
\] These derivatives are uniformly bounded, so \(\phi\) is Lipschitz. At any positive differentiability point its derivative is bounded above by (8) at a minimizer, which is nonpositive by the fixed-point conclusion. Integrate. This step rules out an earlier negative interval outside (3).

\subsection*{3. Classification of relevant fixed points}\label{aux1-classification-of-relevant-fixed-points}

For a list as in (1) put \(p_i=(1-u_i)/k\), \(V_h=\binom kh\prod_i(1-hp_i)\) and \[
 A=\prod_i\frac{1-2p_i}{1-p_i},\qquad V_2/V_1=m A/2.
\] These \(V_h\) are the binomial moments of \(M\). Bonferroni gives \(V_1-V_2\le Z\le V_1-V_2+V_3\), \(V_2-2V_3\le Y\le V_2\); the latter follows by checking each missing count. Also \(V_3/V_1\le C(m A)^2\) by \(1-2x\le(1-x)^2\) with \(x=p_i/(1-p_i)\). We get, uniformly in every finite list, \[
 0\le\beta\le m A,\qquad
 |\beta-m A/2|\le C(m A)^2,\qquad
 \left|\log(Z/V_1)+m A/2\right|\le C(m A)^2.
 \tag{9}
\] For \(m A\le1\) use the displayed Bonferroni bounds. For \(m A>1\) also use \(Z\ge V_1/(1+m A)\) from the second moment of \(M\).

Let \(t=\mathbb E_P(1-U)\) and \(X=(1-U)/(k-1+U)\). Then \[
 \mathbb E A=e^{-d\mathbb E X}\le e^{-dt/k},
 \qquad
 \mathbb E A^2=\exp[-2d\mathbb E X+d\mathbb E X^2].
 \tag{10}
\] If a fixed point has \(t\ge3/4\), (9) first gives \(1-t=O(m^{-1/2})\), then \(1-t=O(1/m)\). In the latter range \(\mathbb E X=1/m+O(m^{-2})\), so (9)--(10) give \[
 \mathbb E_{T_dP} U=\frac{1+O(L/m)}{2m}.
 \tag{11}
\] This also proves that the indicated mean ball is invariant.

If \(t\le1/4\), the only fixed point is \(\delta_1\). In fact, unconditionally the numbers of occurrences of each colour are independent Poisson variables of mean \(dt/k\). Conditional on the list let \(P_1=\Pr(M=1\mid\mathbf U)\). At a fixed point, Cauchy gives \[
 t=\mathbb E(P_1/Z)
 \le [k(1-e^{-dt/k})^{k-1}]^{1/2}\,
          [\mathbb E Z^{-2}]^{1/2}.
 \tag{12}
\] The last expectation is at most \(\exp\{d[(1-1/k)^{-2}-1]\}=m^{O(1)}\). First (12) gives \(t\le\exp(-\Omega(\sqrt m))\), since \(e^{-dt/k}\ge c_0/\sqrt m\). Now use \(1-e^{-dt/k}\le dt/k\) in (12); if \(t>0\), dividing by \(t\) gives \(1\le m^{O(1)}(d/k)^{m/2} t^{m/2-1}=o(1)\).

In the middle \(1/4\le t\le3/4\) we have \(\Phi_d(P)>0\) even without a fixed-point assumption. Indeed \(2V_2\le V_1^2\), so \(Z\ge V_1/(1+V_1)\). The compound Poisson variable \(\log V_1\) has mean \((1-2t)L+O(L/m)\) and variance \(O(L/m)\), uniformly. Therefore \[
 \Phi_d(P)\ge L\left(\min(0,1-2t)+t^2\right)-O(1)
             \ge L/16-O(1).
 \tag{13}
\] Here \(\log Z\ge\min(0,\log V_1)-\log 2\), and \(-\log q\ge(1-u)(1-v)/k\). As \(\Phi_d(\delta_1)=0\), this proves the required exclusion.

\subsubsection*{An alternative bound with no variance estimate}\label{aux1-an-alternative-bound-with-no-variance-estimate}

There is also a direct argument for (13) which works for arbitrary input laws. Put \(t=1-\mathbb E U\) and \(b=\mathbb E V_1=k\exp(-dt/k)\). The factorial moment bound above gives \(Z\ge V_1/(1+V_1)\). Apply the tangent inequality \[
\log(1+V_1)\le\log(1+b)+(V_1-b)/(1+b)
\] before averaging. The linear term vanishes exactly. Also \(\log(1-(1-u)/k)\ge -(1-u)/(k-1)\), so \(\mathbb E\log V_1\ge\log k-dt/(k-1)\). Keeping the first term in the kernel expansion gives \[
\Phi_d(P)\ge\log k-\frac{dt}{k-1}
   -\log(1+k\exp(-dt/k))+\frac{dt^2}{2k}.
\] Write \(L'=\log k\) and \(z=L'-dt/k\). For \(L'\ge64\) in (3), the difference between \(dt/(k-1)\) and \(dt/k\) is at most one. If \(z\ge0\), the right side is at least \((L'-1)t^2-2\). If \(z<0\), it is at least \(L'(1-t)^2-2\). Both bounds are strictly positive on the stated middle interval. \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Second.lean}{The finite missing-count bound}, \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Jensen.lean}{tangent estimate}, \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Lower.lean}{Poisson average} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Middle.lean}{strict exclusion} have separate formal proofs. The large sufficient cutoff keeps the arithmetic short. It is only used in this estimate.

\subsection*{4. Contraction, the derivative and the crossing}\label{aux1-contraction-the-derivative-and-the-crossing}

An \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/SMALL-BRANCH.md}{explicit alternate proof} constructs the fixed point by minimization over an invariant mean ball and proves uniqueness by testing Lipschitz functions. The rest of this section gives the sharper asymptotic estimates used for the crossing.

For a distinguished input \(u\) with remaining list \(\mathbf w\), differentiation gives \(\partial_u Z=\Pr_{\mathbf w}(M=1)/k\) and \(\partial_u Y=2\Pr_{\mathbf w}(M=2)/k\). Since \(Z(\mathbf w,u)\ge(1-1/k)Z(\mathbf w)\) and \(\beta(\mathbf w,u)\le \beta(\mathbf w)/(1-1/k)\), it follows that \[
 |\partial_u\beta(\mathbf w,u)|\le\frac{6}{k}\beta(\mathbf w)
                       \le\frac{6m}{k} A(\mathbf w). \tag{14}
\] For two laws in the mean ball couple the inputs optimally and use the same Poisson list length. Replace inputs one at a time. At any intermediate step, conditional on length \(j\), the expected \(A\) of the other inputs is at most \((1-(1-1/m)/k)^{j-1}\) and they are independent of the distinguished pair. Hence \[
 W_1(T_dP,T_dQ)\le \frac{6dm}{k}
    \exp[-d(1-1/m)/k] W_1(P,Q)=O(L/m)W_1(P,Q).
 \tag{15}
\] Completeness gives the unique small-mean fixed point \(P_d\). Together with §3 and the zero value at \(\delta_1\), this gives \(\phi(d)=\min(0,S(d))\).

Coupling Poisson lists at nearby degrees gives \(W_1(T_dP,T_bP)\le |d-b|\). Thus \(P_d\) is Lipschitz in \(d\). Moreover \(|\iint K\,d\Delta_1\,d\Delta_2|\le C_k W_1(P_1,Q_1)W_1(P_2,Q_2)\) for \(\Delta_i=P_i-Q_i\) by the bounded mixed derivative of \(K\) and independent optimal couplings. Integrating (7) along the segment from \(P_d\) to \(P_b\), and using (15), yields \[
 |\Phi_d(P_b)-\Phi_d(P_d)|\le C_{d,k} W_1(P_b,P_d)^2.
\] Consequently the total derivative of \(S\) equals (8) at the fixed point, proving (4)'s derivative (one-sided at the endpoints). Strict negativity follows from (11).

Finally put \(\bar u=\mathbb E_{P_d}U\). From (9)--(11), \(\mathbb E\log(Z/V_1)=-1/(2m)+O(L/m^2)\). Separating \(V_1\) and the edge term gives \[
 \begin{aligned}
 S(d)={}&\log k+\tfrac d2\log(m/k)-\tfrac1{2m}+O(L/m^2)\\
 &+d\left[\mathbb E\log(1+U/m)
       -\tfrac12\mathbb E\log(1+(U+V-UV)/m)\right].
 \end{aligned}
\] The bracket is \(O(\bar u^2/m+\bar u/m^2)=O(m^{-3})\) by independence, \(0\le U,V\le1\) and Taylor's theorem. This proves (4); \(S\) is positive at \(c=2\) and negative at \(c=0\). As \(\phi\) is nonincreasing and \(S\) crosses zero strictly in (3), the identification of \(d_k^*\) follows.

\textbf{Computability.} Iteration from \(\delta_0\) has geometric \(W_1\) error bounded by (15). One can truncate each Poisson distribution at any finite level, replacing the output on the tail by \(0\), and bound each iteration's additional \(W_1\) error by the tail probability (the approximating law remains in the mean ball). Evaluating (2) only needs the first moment of the discarded degree tail for its vertex error, and the law perturbation is bounded by (7) and the Lipschitz constant of \(K\). These give arbitrary-accuracy finite upper and lower enclosures; the rate in (4) has derivative in magnitude at least \((1-\bar u)^2/(2k)\). Thus interval subdivision locates the crossing to any desired precision without having to certify signs at an exact tie. The theorem does not supply a numerical starting value of \(k\).

\clearpage
\phantomsection\hypertarget{proof2}{}
\addcontentsline{toc}{section}{ER II. The quenched warning exponent by finite trees and ordinary pairings}
\markright{\small\sffamily\color{linkink}ER II / Counting on a fixed tree}
\kicker{PROOF SUPPLEMENT}
\section*{ER II. The quenched warning exponent by finite trees and ordinary pairings}\label{aux2-er-ii.-the-quenched-warning-exponent-by-finite-trees-and-ordinary-pairings}

We obtain the exact first exponent and formulate the remaining low-overlap inequality. The other overlaps are handled separately. We do \textbf{not} assume a continuous scalar recursion can be imposed as an exact finite-graph constraint.

Throughout \(m=k-1\), \(L=\log m\), \(k\) is sufficiently large and fixed, \(d=(2k-1)\log k-c\), \(0\le c\le2\). Use the small-mean law \(P_d\), update \(\beta\), vertex normalization \(Z\), edge normalization \(q\) and rate \(S=S(d)\) of \hyperlink{proof1}{ER I}. Put \(\vartheta_u(*)=u,\ \vartheta_u(i)=(1-u)/k\), and \(B(x,y)=1\) unless \(x=y\) is a hard colour, when \(B=0\). All logs are natural.

\subsection*{1. Reference process}\label{aux2-reference-process}

Take an ordered Poisson Galton--Watson tree. Its root has \(D\sim\mathrm{Po}(d)\) ordered sockets. At a vertex reached across a socket there are \(1+\mathrm{Po}(d)\) sockets with the back socket uniformly located, independently; the others have independent descendant trees. Thus the two sides of a directed edge under the socket-biased law are independent such cavity trees, each including the position of its back socket. The expectation of a directed-edge function is the expected sum over all root sockets divided by \(d\), by \(j\Pr(D=j)=d\Pr(D=j-1)\).

For each oriented edge \(v\to w\) define \(u_{v\to w}\) by updating \(\beta\) on the incoming scalars to \(v\) other than from \(w\). There is a canonical measurable solution from the unmarked tree alone: initialize the boundary at zero at distance \(t\), then let \(t\) grow. On a random directed side the mean absolute difference of consecutive iterations contracts by (15) of ER I (its proof works with any coupled pair used independently in the subtrees). These differences are summable, giving almost sure and \(L^1\) convergence. The limit has law \(P_d\). This works simultaneously at every edge by first constructing the messages from descendants, then computing the remaining ones successively down from the root.

A valid ordered word consists of incoming letters missing at least one hard colour. Its centre is the unique missing colour if exactly one is missing, and \(*\) otherwise. The output on each socket is the centre computed after omitting that socket. A \textbf{warning assignment} is a choice of valid words such that every port \((x,y)\) (outgoing, incoming) is matched to \((y,x)\). No scalar labels are imposed on the finite graph.

Conditional on the whole unmarked tree \(T\), let \(\pi_T\) at a root \(v\) be the law of independent inputs \(\vartheta_{u_{i\to v}}\) conditioned on validity. Its port on \(e=(v,w)\) has law \[
 \omega_e(x,y)=
 \frac{\vartheta_{u_{v\to w}}(x)\vartheta_{u_{w\to v}}(y)B(x,y)}
      {q(u_{v\to w},u_{w\to v})}.
 \tag{1}
\] Indeed excluding the socket gives the first factor conditionally on validity of the smaller list, and adding the input uses ER I (5). This port law agrees under reversal. Hence there is a consistent conditional Markov law on the whole tree: draw the root word, then independently the neighbouring words given the required reversed port, and continue. Zero-mass states are never required. Its conditional probability on a finite connected set is the product of star probabilities divided by those of the internal ports, on compatible states. This proves rerooting consistency and conditional independence across a cut given the port and unmarked tree. Call the resulting law \(Q\). It is invariant under colour permutations.

\subsection*{2. Two local entropy quantities}\label{aux2-two-local-entropy-quantities}

Let \(T_t\) contain the root degree and all incoming \textbf{unmarked} half-tree histories of depth \(t\). Depth zero is empty; depth \(t+1\) consists of a degree, a back-socket position, and the ordered depth-\(t\) histories of the other incoming branches. Let \(U_t,V_t\) be the two depth-\(t\) histories at an oriented edge. At a root socket its outgoing history is computable from \(T_t\). The same definitions apply to multigraphs by nonbacktracking unfolding.

For a consistent law \(\mathcal N\) with this unmarked tree marginal, recording one or two replicas of warnings, put \[
 A_t(\mathcal N)=H_{\mathcal N}(W\mid T_t)
      -\frac d2 H_{\mathcal N}(X,Y\mid U_t,V_t).
 \tag{2}
\] Here \(W\) is the root word or pair of words, and \(X,Y\) the two labels on a directed edge (label pairs for two replicas), under socket bias. We require consistent reversal and rerooting; in particular any subsequential local limit of empirical laws with this unmarked limit and uniformly integrable degrees suffices. The entropies are bounded by \(2d\log(k+1)\) and \(4\log(k+1)\) respectively. Increasing the histories and truncating large root degrees gives a limit \(A_\infty\) with the full unmarked tree revealed.

\textbf{Single law.} We have \[
 A_\infty(Q)=\mathbb E\log Z(\mathbf u)-\frac d2\mathbb E\log q(U,V)=S.
 \tag{3}
\] For the root use the log likelihood \(\sum_i\log\vartheta_{u_i}(y_i)-\log Z(\mathbf u)\). At the edge use (1); both letter terms cancel the root sum by socket averaging and reversal. The identities on positive supports are integrable: the port probability of any single letter is bounded above by its \(\vartheta\) weight divided by \(1-1/k\), and normalizations have linear log bounds in the degree.

\textbf{Pair law.} Suppose both single marked marginals are exactly \(Q\). Write \(\nu_T\) for the conditional law of both root words given \(T\), and \(H_e\) for that of their ports given the full unmarked oriented edge tree. Then exactly \[
 A_\infty(\mathcal N)=2S+\mathcal F(\mathcal N),\qquad
 \mathcal F(\mathcal N)=
 \frac d2\,\mathbb E_{\rm edge}D(H_e\|\omega_e^{\otimes2})
       -\mathbb E_{\rm root}D(\nu_T\|\pi_T^{\otimes2}).
 \tag{4}
\] This is the conditional mutual information identity. In particular one cannot just take the divergence of a single averaged port table here.

Moreover \(A_t\) is \textbf{nonincreasing} in \(t\). The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/ENTROPY.md}{finite proof} uses an explicit reversal on pointed outcomes. It allows arbitrary dependence of the words across the replicas. Reveal the last layer of each incoming half-tree independently given \(T_t\). The vertex entropy drop is the information about all new layers given \(T_t\), at least the sum of the separate informations by conditional independence. In each summand retain just the corresponding port in place of the entire word. The old conditioning consists exactly of the old incoming history and the \emph{one-step-longer} outgoing history, since the back position is recorded. The edge entropy drop is the information about the two new layers given both old sides, at most the sum of the two informations each also conditioned on the other new layer, by independence of the sides. Indeed, let \(A,B\) denote the two new layers, \(C\) the old sides and \(P\) the port. Since \(I(A;B\mid C)=0\), the chain rule gives
\[
 I(P;A\mid B,C)+I(P;B\mid A,C)-I(P;A,B\mid C)
 =I(A;B\mid P,C)\ge0 .
\]
Socket averaging and reversal prove the claim. This monotonicity concerns the uncentred (2), \textbf{not} automatically the difference of the pair and two single expressions.

\subsection*{3. Exact counting and an upper bound for every pair limit}\label{aux2-exact-counting-and-an-upper-bound-for-every-pair-limit}

For a finite bound with explicit polynomial losses, see \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/TYPES.md}{Counting by replacing one label}.

Use an ordered-socket configuration model on \(n\) vertices with prescribed degree frequencies \(f^{(n)}\) tending to \(\mathrm{Po}(d)\) with convergence of the first moment, and even total \(N\). The degrees may be assigned to labelled vertices in any fixed way. A vertex records \(T_t\) and its word(s), and hence also all outgoing histories at depth \(t\). A socket records both histories and both letters. The sole intervertex constraint is reversal of this socket record: the recursive histories then agree with the actual nonbacktracking unfolding by induction on depth. There is \textbf{no multiplicity of history assignments}.

For fixed finite alphabets let \(\rho\) be the empirical vertex record and \(\sigma\) the socket record. The expected number at this profile has log divided by \(n\) equal to \[
 H(\rho)-H(f^{(n)})-\frac{N}{2n}H(\sigma)+o_n(1)
 \tag{5}
\] on feasible integral profiles. The multinomial factor within each degree gives the first difference. For every non-self unordered pair of opposite socket classes of count \(b\), multiply by \(b!\); for a self class of even count \(b\), multiply by \((b-1)!!\). Divide by \((N-1)!!\) and use Stirling. The number of profiles is polynomial at fixed alphabets.

At a Poisson tree limit the unmarked entropy cancels exactly: \[
 H(T_t)=H(D)+dH(U_t),\qquad H(U_t,V_t)=2H(U_t).
 \tag{6}
\] Thus (5) limits to (2). The same cancellation holds at any bounded-degree distribution using its size-biased independent excess law.

Here are details for using (5) as an upper bound with unbounded degrees. At fixed \(t\) truncate every positive-depth half-history rooted at degree \(>K\) to a special symbol; for a vertex of such degree keep the degree and its list of incoming truncated histories and letter(s). Its outgoing history is the special symbol at positive depth. The choices at these vertices are bounded by \(\exp(C_{K,t}\sum_{j>K} j n_j)\) where \(C_{K,t}\le C_{k,t}(K+1)^{t+1}\) by recursion on the finite alphabet size. The socket record alphabet remains fixed, so its factorial bound is unchanged. First let \(n\to\infty\) and then \(K\to\infty\): the limiting Poisson tail makes the allowance vanish. The unmarked entropies at fixed \(t\) are finite by (6), so the truncated entropies converge as well. Consequently the upper exponential rate of the number of assignments or pairs with any prescribed local limit is at most \(A_t\) for every \(t\), hence at most \(A_\infty\). For restrictions with several possible limits, extract one common maximizing subsequence by binning a slowly growing list of bounded local frequencies with shrinking mesh. The number of bins can be made \(\exp(o(n))\); tightness follows from the specified unmarked local limit and finite alphabets of decorations on each finite tree. Apply the fixed-\(t,K\) bounds within this subsequence. Extra restrictions not recorded in the histograms are permitted.

\subsection*{4. Attaining the planted single law}\label{aux2-attaining-the-planted-single-law}

First replace \(\mathrm{Po}(d)\) by its truncation conditioned on \(D\le K\) for \(K\) large at fixed \(k,d\). The excess distribution is \(\mathrm{Po}(d)\) conditioned on being at most \(K-1\). Use this \textbf{excess} law for the scalar recursion only, and the original truncated degree law at the root. The small-mean invariant ball and contraction of ER I persist for sufficiently large \(K\): uniformly in the input law the mean error is bounded by the discarded probability, and the coupling estimate before the Poisson average in (15) is bounded by \(6mj(1-(1-1/m)/k)^{j-1}/k\) at positive length \(j\). Thus the fixed laws converge in \(W_1\) and the rooted processes converge locally to \(Q\). For the latter assertion first approximate the scalar fields by a common finite depth using the uniform geometric error in mean, and then pass to \(K\to\infty\) at that depth. On any bounded rooted exploration apply the conditional star and port formulas from §1, cutting off positive denominators away from zero; discarded small-mass ports have correspondingly small probability under the conditional law. The degrees in bounded-radius explorations are tight by the bounded moments. The single rates converge by the linear integrable bounds in (3).

At fixed \(K,t\) take the actual one-star and socket profiles of this truncated reference in (5). They satisfy all linear reversal and degree equations, including normalization. Approximate by rational profiles on the same support, since a rational polytope has dense rational points on each nonempty face. Here the degree frequencies too are allowed to approximate the truncated law. Multiply by an even common denominator to ensure integrality and even self counts. For all \(n\) use the largest fitting multiple and fill the bounded remainder by isolates with empty word. Conditional on this profile, match reversed classes uniformly. The expected count is given by (5) up to the arbitrarily small rounding error.

The local limit in this counting measure is the Markov gluing of the finite profiles. For any bounded exploration, a repeated socket or vertex has probability \(O(1/n)\) on the fixed positive classes; the next word is sampled from the target record conditional on the reversed port. Two bounded explorations likewise prove concentration of bounded local frequencies. Taking rational tolerances to zero yields the gluing of the exact depth-\(t\) reference profiles.

As \(t\to\infty\), these gluings converge locally to the full truncated reference. To verify this start at a terminal vertex of a fixed finite exploration. Its conditional expectation for a bounded word test given the entering edge histories and port is the conditional expectation in the reference itself. It converges in \(L^1\) by the increasing-history martingale theorem. Induct up the finite tree: given the vertex record, multiply the child conditional expectations and the vertex test. The error from replacing each child function by its full-limit version is \(o(1)\) in \(L^1\), since the exact-profile distribution of each child edge record is the one in the reference (sum over the at most \(K\) children by socket averaging). The remaining conditional expectation converges again by the martingale theorem. The reference product rule for the full-limit functions is precisely the conditional independence in §1. This treats indicator tests of any fixed finite pattern at fixed \(K\) before letting \(K\) grow.

Taking a slow diagonal in \(K,t\), rational accuracy, number of tested local patterns and \(n\), choose degree laws \(f^{(n)}\) and shrinking local tolerances so that, for \(Z_n\) counting exact warning assignments whose empirical marked rooted neighbourhoods agree with \(Q\) within these tests, \[
 \frac1n\log\mathbb E Z_n\longrightarrow S,\qquad
 f^{(n)}\longrightarrow\mathrm{Po}(d)
 \quad\text{with convergence of all fixed moments}.
 \tag{7}
\] The lower limit follows from the construction; the upper limit follows from §3. The maximum degree may grow slower than \(\log\log n\), and we include convergence of \(\sum_j f_j^{(n)}\log(j!)\). This histogram has probability \(\exp(-o(n))\) for a list of \(N\) independent uniform vertex names paired consecutively: its probability is \[
 \frac{n!}{\prod n_j!}\frac{N!}{n^N\prod(j!)^{n_j}},
\] whose log rate tends to zero by the Poisson formula and moment convergence. Hence a subexponential success estimate in this model suffices for the ordinary sparse random graph. Degrees may equivalently be assigned by uniform permutation of this histogram.

\subsection*{5. The information inequality proved in ER IV--VI}\label{aux2-precise-remaining-central-inequality}

The desired statement at some fixed sufficiently small \(\eta>0\), for all sufficiently large \(k\), is \[
 \boxed{\quad
 \max_{i,j\in[k]}\Pr_{\mathcal N}(C_1=i,C_2=j)\le\eta/m
              \quad\Longrightarrow\quad
 \mathcal F(\mathcal N)\le0 .
 \quad} \tag{8}
\] Here \(C_1,C_2\) are the two root centres, \(\mathcal N\) ranges over joint marked tree limits with the prescribed single laws \(Q\), and \(\mathcal F\) is (4). The overlap is \textbf{averaged over the tree}, not conditioned on a particular degree or history. Only actual joint local limits are needed. The independent coupling given the unmarked tree attains equality. By §3 this inequality, if established, gives the second-moment exponential rate bound \(2S\) in the low region, with no Gaussian or lattice-prefactor requirement.

ER III handles the complementary region. ER IV--VI prove (8) by controlling the information shared by two warnings after conditioning on the tree. Section 3 of the main text then transfers approximate colourability with probability \(\exp(-o(n))\) to colourability with high probability at every strictly smaller density.

\clearpage
\phantomsection\hypertarget{proof3}{}
\addcontentsline{toc}{section}{ER III. Removing every noncentral overlap without uniform mixing of tiny history classes}
\markright{\small\sffamily\color{linkink}ER III / Noncentral overlaps}
\kicker{PROOF SUPPLEMENT}
\section*{ER III. Removing every noncentral overlap without uniform mixing of tiny history classes}\label{aux3-er-iii.-removing-every-noncentral-overlap-without-uniform-mixing-of-tiny-history-classes}

This chapter continues \hyperlink{proof2}{ER II}. We assume only its first moment construction, not its central inequality. We reduce the lower side to ER II (8), proved in ER IV--VI. The trick for very small rearrangements is a self-bound on the \textbf{second moment} using an ordinary rare-graph probability. We never assert that an exponentially rare uncoloured dense-set obstruction is independently rare after planting the warnings.

Take the model, tolerances, \(Q\), \(Z_n\), \(d,k,m,L,S\) in ER II, with \(S>0\). Put \(s_*=\log k+(d/2)\log(m/k)\); \hyperlink{proof1}{ER I} gives \[
 S=s_*-\frac1{2m}+O(L/m^2),\qquad c\ge1-O(L/m).
 \tag{1}
\] A centre in a warning assignment is called hard when it is a colour, soft when it is \(*\). A soft vertex has the list of missing hard colours, of size at least two. Hard vertices send their colour except on ports receiving a singleton alternative; they send \(*\) on those. Soft vertices send only \(*\). Across any edge with a soft endpoint a hard neighbour sends its colour. Two hard vertices on an edge have different colours: either one sends its colour, or neither does, the latter impossible since a wildcard input is not a singleton colour. The residual graph consists of soft vertices and the edges between them with intersecting lists.

\subsection*{1. Local tree bounds}\label{aux3-local-tree-bounds}

Fix the large absolute integer \(R=10^6\) before taking \(k\) sufficiently large. Draw a directed \textbf{weak arrow} \(v\to w\) if \(v\) is hard, receives a hard colour from \(w\), and receives that colour between one and \(R\) times in all. For a hard root \(v\) let \(W_v\) include \(v\) and all its weak predecessors along simple paths in the tree. For every soft neighbour \(w\) of \(W_v\), take \(w\) and all residual subtrees reached from its other soft neighbours, \textbf{without} requiring list intersection on the first soft--soft step out of \(w\). Let \(Y_v\) count the sizes of these attachments on the tree. For a soft root put both quantities zero. Under \(Q\) we have \[
 \begin{split}
 \Pr(\text{soft})&=(1+O(L/m))/(2m),\\
 \Pr(\text{root incident to a residual edge})&=O(L/m^2),\\
 \mathbb E\big[\mathbf1_{\{v\ {\rm hard}\}}\,
       \exp\{ (L/4)(|W_v|-1)+Y_v/d^2\}\big]&\le C .
 \end{split} \tag{2}
\] Residual components have exponential tails. Here and below \(C\) may depend on the absolute choice of \(R\). The first line is (11) of ER I because a root has the same degree law as a directed excess tree.

We detail the counting proof, since treating high-depth socket types as uniformly interchangeable would be invalid. Sum rooted embedded finite subtrees in the Poisson reference, exposing words at their vertices. On every internal edge the product of the two incoming letter factors divided by (1) of ER II leaves exactly the factor \(q\le1\) on compatible states. The outside branches have independent scalar laws \(P_d\). If an exposed vertex has \(h\) internal incidences, its normalization costs at most \((1-1/k)^{-h}/Z_{\rm ext}\), by adding the internal letters one at a time. Given centre types the internal ports have at most four choices per edge; incompatible choices can be dropped. The Poisson factorial identity for \(\ell\) chosen children gives \(d^\ell\) times an independent \(\mathrm{Po}(d)\) number of remaining children; when summing unordered groups of \(\ell\) branches divide by \(\ell!\) (or use ordered choices with this divisor before summing the independent alternatives). Thus the factors for all internal edges including the normalizations cost at most \(C d\) per child, leaving independent exterior trials at every selected vertex.

For an exterior Poisson list put \(p_i=(1-u_i)/k\) and \(X_i=p_i/(1-p_i)\). By the second moment of the missing count, \(Z_{\rm ext}^{-1}\le 1+k^{-1}\prod(1-p_i)^{-1}\). Avoiding \(s\) specified colours in this exterior costs, including this normalization, \[
 \mathbb E\left[\prod_i(1-s p_i)/Z_{\rm ext}\right]
 \le e^{-ds\mathbb E p}+k^{-1} e^{-d(s-1)\mathbb E X}
 \le C^s m^{1-2s}\qquad(1\le s\le k).
 \tag{3}
\] Indeed both \(d\mathbb E p\) and \(d\mathbb E X\) equal \(2L+O(L/m)\). A specified hard colour costs \(C/m\); the sum over hard roots costs \(C\). A weak child with specified parent colour must also have at most \(R\) occurrences of that parent colour externally. Choose these positions by Poisson factorial moments, paying at most \((C d/k)^j/j!\) for \(0\le j\le R\) and use (3) with \(s=2\) on the rest. Summing its own hard colour gives at most \(C_R(1+L)^R/m^2\). The parent colour is indeed distinct. A specified soft list of size \(s\ge2\) costs (3); its sum over lists costs at most \(C^s m^{1-s}/s!\), and requiring intersection with a given list of size \(r\) multiplies the bound by \(rs/k\) by symmetry of the majorant.

Here are explicit summability checks. In a sum over rooted connected soft subtrees with each vertex given an extra factor \(e^2\), a child meeting a parent list of size \(r\) contributes at most \(C_1 r/m^2\) \textbf{before} its incoming edge factor \(C d\). This holds by induction on depth: the total descendant multiplier at a child of list size \(s\) is bounded by \(\exp(Cd C_1 s/m^2)\le e^s\), and the preceding list sum with \(e^{2+s}\) gives the same bound for a sufficiently large fixed \(C_1\). A free soft root therefore contributes \(O(1/m)\), and one having an intersecting soft child contributes \(O(d/m^3)=O(L/m^2)\). These estimates imply the tail statement by summing connected subtrees of arbitrary size.

For a soft attachment at \(w\), expand its exponential multiplier as one plus a remainder. The factor at \(w\) is \(e^{1/d^2}\); at each of its soft children the residual branch of size \(j\) gives \(1+(e^{j/d^2}-1)\), whose second term costs at most \(d^{-2}e^{2j}\). Thus selecting the remainder on the attachment, before the incoming edge factor, costs at most \[
 \frac C m\left[(e^{1/d^2}-1)
            +e^{1/d^2}\big(\exp(Cd/(m d^2))-1\big)\right]
       =O(1/(md^2)+1/(m^2d)).
\] The prefactor sums the soft lists at \(w\); the exponential sums the selected child branches, using the preceding free soft-root bound, with the first soft--soft intersection dropped. Hence summing the attachments at a hard vertex costs a bounded factor. A chosen weak predecessor then costs at most \(C_R d(1+L)^R m^{-2}m^{1/4}=o(1)\) including its edge and exponential weight. Iterating the same unordered-children bound gives a bounded total at a hard root (for example the branch sum with descendants is at most twice the one-branch bound for large \(m\)). Taking finite-depth truncations first proves (2), as well as finiteness of the weak trees. The probability of a nonbacktracking path of weak arrows of length \(t\) \textbf{starting} at a uniform vertex is also \(o_t(1)\): by reversal/counting ordered endpoint pairs its expected number equals that of corresponding paths ending at the root, bounded by the same geometric path count. Here the limit in \(t\) is for fixed large \(k\).

What will be used in finite graphs is the following uniform consequence. If the hard seed set has size \(bn\) and the empirical local limit is \(Q\), then the fraction reachable \textbf{backwards} in at most any fixed number of weak steps is at most \[
  b+\frac{4b}L\big(\log(1/b)+O(1)\big)+o_n(1),
 \tag{4}
\] and the fraction in soft attachments reached in a further fixed number of steps is at most \(d^2 b(\log(1/b)+O(1))+o_n(1)\). Use the truncated versions of the variables in (2), Jensen on a set of mass \(b\), and local convergence. For unbounded finite-radius statistics with fixed depth, uniform integrability follows from convergence of all degree moments: counts of bounded-length walks and their squares are bounded in average by fixed higher degree moments, e.g.~write a walk sum using the stationary degree-biased walk and apply Hölder to the product of the visited degrees. Thus the assertions for each bounded range hold uniformly in the choice of seeds; for \(b\to0\) they give vanishing fractions. To use arbitrarily long paths below we separately discard vertices starting long weak paths and vertices in large residual components, in the order \(n\to\infty\), then the fixed cutoff to infinity. No empirical exponential-moment hypothesis is being assumed.

\subsection*{2. Extensions and multiplicity}\label{aux3-extensions-and-multiplicity}

Among counted assignments, the vertices in residual components that contain a cycle form an \(o(n)\) set: large components have vanishing tails by §1, and a bounded cyclic component is locally visible and absent from the tree. Delete the residual edges of such components and greedily colour the remaining trees from their lists. This gives full colourings with \(o(n)\) conflicts, by degree uniform integrability. In fact an assignment has at least \[
 \exp\left\{n\left[\frac{\log 2}{2m}-O(L/m^2)-o_n(1)\right]\right\}
 \tag{5}
\] such extensions that are balanced up to \(o(n)\) separately at each fixed degree. Each isolated soft vertex has at least two choices, and (2) gives their count. To see the balance assertion, sample independent uniform list colourings on tree components (and independent list choices on discarded cyclic components). The expected degreewise frequencies tend to the symmetric ones by local convergence, first restricting to bounded components. Independence on bounded components and the small fraction in the remaining ones imply concentration, by taking the size cutoff to infinity. Use a slow diagonal for degree tolerances.

For finite balance tests, a multiplicity bound independent of the colour alphabet and the resulting pair-count inequality, see \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/BITS.md}{One bit per supported set}.

Conversely each such extension is compatible with only \(\exp(o(n))\) counted assignments on its graph. Indeed suppose a vertex soft in the first assignment is hard in the second with the common extension colour. It must now receive a hard message of some other colour from its first list. The sender was soft in the first assignment since any hard neighbour there forbade its colour. Thus the edge belongs to the first residual graph. Because the sender is sending a hard colour, its other inputs suffice to supply every other colour. Repeating gives a nonbacktracking walk and hence a cyclic residual component. By symmetry any two hard-centre assignments over that extension differ only on \(o(n)\) vertices, and this leaves \(\exp(o(n))\) choices.

For fixed hard centres, all edges with a soft endpoint are determined. Within a hard bichromatic subgraph an oriented edge sends its colour iff some incoming edge of the opposite colour other than the reverse sends its colour. Thus the bits obey Boolean OR on the directed nonbacktracking edge graph. They are constant on each strongly connected component containing a directed cycle, and all other bits are then determined by topological order. Each cyclic component uses the directed edges of a graph cycle, by taking a shortest repeated-vertex segment of a closed nonbacktracking walk. Different components use disjoint directed edges. The number of short cycles of each fixed length is \(o(n)\) by the unmarked local limit and degree moments, and the number of disjoint directed cycles longer than \(g\) is at most \(N/g\). Taking \(g\to\infty\) gives \(\exp(o(n))\) choices, as claimed.

\subsection*{\texorpdfstring{3. First pruning: changes larger than \(m^{-3/2}n\)}{3. First pruning: changes larger than m\^{}\{-3/2\}n}}\label{aux3-first-pruning-changes-larger-than-m-32n}

Call a set \(A\) of hard vertices supported if every \(v\in A\) has an alternative \(b(v)\) such that \textbf{all} ports receiving \(b(v)\) at \(v\) point into \(A\). There is an absolute \(\delta>0\) such that discarding assignments admitting such a set with \[
 |A|\ge m^{-3/2}n,\qquad
 |A\cap\{\text{hard colour }a\}|\le\delta n/k\quad\text{for every }a
 \tag{6}
\] preserves (7) of ER II. We may pay a fixed error here only because of the lower cutoff on \(|A|\).

To prove this statement temporarily use a homogeneous wildcard probability \(\alpha=1/(2m)\), \(\theta=\vartheta_\alpha\), \(p=(1-\alpha)/k\), \(q_0=1-kp^2\), and independently draw stars of degree \(j\) from iid \(\theta\) conditioned on validity of probability \(Z_j\). Put \(\omega^0(x,y)=\theta_x\theta_y B(x,y)/q_0\). Discard the history restrictions for an upper bound. Let \(C\) count the directed port states of the sampled stars, \(P_0\) be the count law of \(N\) independent \(\omega^0\)-ports and \(P_e\) the count law of \(N/2\) independent \(\omega^0\)-ports each accompanied by its reversal. The expected count has prefactor
\((\prod_v Z_{\deg v})q_0^{-N/2}\)
and the remaining expectation over stars has weight \(P_e(C)/P_0(C)\). Indeed, on a compatible edge the incoming factors multiply to \(q_0\omega^0(x,y)\). After extracting the prefactor, the reciprocal port weight on reverse pairs, zero otherwise, is the density of a port and its reversal relative to two independent ports. A uniform permutation of the sockets puts their labels in uniform order conditional on the counts. Averaging this density over the permutation gives the stated ratio. The conditional matching within reversed classes is uniform. On any symmetric empirical table \(H\) its extra likelihood factor is at most \(\exp\{(N/2)D(H\|\omega^0)+o(n)\}\) by Stirling. Before this factor the rate is \[
 \sum_j f_j\log Z_j-\frac d2\log q_0
     =s_*-\frac1{2m}+O(L/m^2)=S+O(L/m^2),
 \qquad f_j=e^{-d}d^j/j!,
\] by ER I (9)--(11), which have the same estimates at the indicated atom.

The actual empirical \(H\) tends to \(\mathbb E\omega_e\) in ER II (1), where the two scalars are independent, have mean \(\alpha+O(L/m^2)\) and second moment \(O(m^{-2})\) by ER I (9)--(11). Comparing the four classes hard--hard, hard--soft, soft--hard and soft--soft, the relative errors against \(\omega^0\) are respectively \(O(L/m^2)\), \(O(L/m)\), \(O(L/m)\), \(O(L/m)\). For example use \(1/q(u,v)=1+O(1/m)\) for classes with a wildcard, independence for the double wildcard and normalization for hard--hard. Each class is uniform by colour symmetry. Hence \((d/2)D(H\|\omega^0)=O(L^3/m^2)+o_n(1)\) by chi-square. Every admissible matching class has at least \(c_1 L n/k\) sockets for some \(c_1>0\).

For an upper bound on the bad count we may now average over iid \(\mathrm{Po}(d)\) degrees at cost \(\exp(o(n))\), because the required histogram has subexponential probability and the event is permutation-invariant. For a prescribed support vertex of colour \(a\) and alternative \(b\), specify its \(t\ge1\) selected ports receiving \(b\), and \(u'\) additional, nonselected ports with prescribed input letters. If \(h=t+u'\), the probability \textbf{summed over ordered distinct slots} is at most \[
 \frac C{k m^2}(C L)^h .
 \tag{7}
\] Indeed apply Poisson factorial moments, paying \((C d/m)^h\) and at most \((1-1/k)^{-h}\) from the normalization; the other inputs avoid \(a,b\) and (3) with the constant field gives \(O(m^{-3})\). The probability of specifying \(j\) distinct non-self matches is at most \((C k/(Ln))^j\) by falling factorials in the bijections, even if nearly exhausted. Every selected match is non-self.

For completeness the remaining selection sum is as follows. Let \(s_a\) count the vertices of colour \(a\) in \(A\), \(\rho_a=ks_a/n\) and \(A_{ab}\) those with alternative \(b\). A singly selected edge from \(v\) goes to a vertex of colour \(b(v)\), using an additional specified input there. Its cost including both slots in (7) and its match is at most \(C L\rho_{b(v)}\) summing that vertex. A doubly selected match must join \(A_{ab}\) to \(A_{ba}\) and costs \(\lambda=C L k/n\) per specified vertex pair. If \(t=1\) the vertex sends a wildcard along that selection so it cannot be double. Thus a vertex of double degree zero or one must have at least one single selection. The multiplicities \(n_{vw}\) of double edges cost the divisor \(\prod n_{vw}!\), and the single selections leaving each \(v\) cost a divisor \(u_v!\) for their number \(u_v\). This follows by first ordering all incidences at the vertices, then forgetting simultaneous orders of the parallel doubles and the order of the singles. No second divisor for double edges is used.

After summing the singles we pay \(\exp(C L\rho_{b(v)})\) and an extra \(\min(1,C L\rho_{b(v)})\) when the double degree is at most one. Sum the doubles in each bipartite block by independent Poisson multiplicities of mean \(\lambda\), paying \(\exp(\lambda |A_{ab}||A_{ba}|)\). Separate the two sides by Cauchy: on one side the double degrees are independent Poisson with means at most \(C L\rho_b\). The expected \textbf{square} of the extra factor is at most \((C' L\rho_b)^2\), since the probability of degree at least two is at most the square of the mean. This gives \(C' L\rho_{b(v)}\) per vertex after square roots. The exponential prefactors are at most \(m^{C\delta |A|}\). Sum the alternative choices via \(\sum_b\rho_b=k|A|/n\), then sum centres and sets. The bound at \(s=|A|\) relative to the homogeneous prefactor is \[
 \binom ns k^s
 \left[\frac C{k m^2}m^{C\delta}L\,\frac{ks}{n}\right]^s
       \le [C' L m^{-1+C\delta}]^s.
 \tag{8}
\] Choose \(\delta\) sufficiently small. The exponential saving for \(s\ge m^{-3/2}n\) dominates the entire \(O(L^3/m^2)n\) error above for large \(m\). This proves the discard assertion. Write \(Z'_n\) for the remaining count; \(\mathbb E Z'_n=\exp(nS+o(n))\).

\subsection*{4. Tiny changes: a bootstrap against an uncoloured dense set}\label{aux3-tiny-changes-a-bootstrap-against-an-uncoloured-dense-set}

Call a pair near if, after a colour permutation, at most \(\delta n/k\) hard vertices of the first in each colour change colour or become soft in the second. Write \(A\) for all these vertices. Every \(v\in A\) has an alternative \(b(v)\) absent among unchanged hard neighbours: take its new colour if hard, or any other colour than its old one in its second list if soft. An input of this colour in the first assignment comes from a hard neighbour of that colour. Thus \(A\) is supported, and \(x=|A|/n<m^{-3/2}\) by §3.

For each \(v\in A\) choose one such witness. Let \(B_0\) be the vertices with more than \(R\) inputs of their witness colour; put \(b=|B_0|/n\). There are two deterministic constraints.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  One may follow chosen supports from \(A\setminus B_0\), along weak arrows, to \(B_0\) or for arbitrarily many nonbacktracking steps. Indeed when arriving at a vertex, that vertex sent a hard letter to the preceding one; excluding the back socket it still receives all alternatives. Also each vertex with just one selected support cannot form a double selection. Counting selected incidences therefore gives \[
   e(A)\ge |A|+r |B_0|,\qquad r=(R-1)/2 ,
   \tag{9}
  \] where \(e(A)\) counts internal edge occurrences: witness size one pays one full edge, size at least two pays at least half the size.
\item
  Let \(P\) be the vertices soft in the first and hard in the second. Except in cyclic residual components of the first, each belongs to an attachment of \(A\) as in §1. Indeed away from neighbours of \(A\) the new colour must belong to the first list (otherwise forbidden by an unchanged hard neighbour). Another colour of that list must now be received from a hard sender. That sender was soft originally, since the vertex is not adjacent to \(A\). If the sender is adjacent to \(A\), we reach an attachment, allowing the last soft--soft edge not to be residual. Otherwise the sender's new colour is in both first lists, giving a residual edge. Continue without retracing using the fact that the sender's other inputs suffice. This proves the assertion. Also \(|P|\le |A|+o(n)\) by the single hard counts.
\end{enumerate}

Pass to any subsequence with limiting \(b,x\). By (4) and the first deterministic constraint, the possible vertices in \(A\) for given \(B_0\) are covered, up to a vanishing fraction, by its weak predecessors. More explicitly use paths of length at most \(t\) and also include \textbf{all} vertices of the first assignment starting a nonbacktracking weak path of length \(t\). The second set has vanishing limiting fraction as \(t\to\infty\) by §1. For \(P\) use in addition the attachments of these sets, discarding all vertices in large residual components. The vertices within two steps of the exceptional set have vanishing fraction by degree moment bounds, and the residual components meeting those neighbours likewise have vanishing total fraction, by cutting off component sizes first. These deterministic supersets depend only on the first assignment and \(B_0\), not on the witnesses. Thus when \(b=0\) in the limit, \(x=0\) and the number of possible second assignments per first has zero log rate by §2. If \(b>0\) in the limit, put \(J=\log(1/b)\). Since \(J\ge1.5L\), the limiting bounds for \(A\) and \(P\) candidate fractions are at most \[
 20 bJ/L,\qquad 4 d^2 b J
 \tag{10}
\] respectively; we use slack to absorb fixed constants in (4) at sufficiently large \(m\).

In this latter case the log number per vertex of possible second assignments at the specified seed size is at most \(500 bJ\) in the limit. Indeed choosing \(B_0\) costs at most \(b(1+J)\); each position of the first superset can be unchanged or receive a new label, costing at most \((20 bJ/L)\log(k+2)\). For the promotions to hard use at most \(20 bJ/L\) mass among at most \(4d^2 bJ\) possibilities with \(k\) choices each. The binomial bound gives at most \((20 bJ/L)\log(e k\cdot 4d^2 L/20)\) for large \(m\) (enlarging the abstract candidate set beyond \(n\) is harmless). Finally the permutation and the remaining warning bits cost \(o(n)\) logarithm by §2. The same zero-rate conclusion for \(b\to0\) follows by first limiting the candidate fractions, then using continuity of binary entropy.

Yet (9) has probability at most \(\exp[-2000 bJ n+o(n)]\) for positive limiting \(b\). Indeed ignore the degree histogram at subexponential cost by ER II (7), and test all sets of fraction \(x\) against the original \(N/2\) independent vertex pairs. For each set a pair lies inside with probability \(x^2\). The binomial expectation bound and the union bound give log rate at most \[
 x\log(e/x)+(x+rb)\log\frac{e d x^2}{2(x+rb)}
       \le x\log(Cd)-rb\log(1/(C d x)).
\] By (10) the first term is at most \(40 bJ\) for large \(m\). Moreover \(\log(1/(Cdx))\ge J/5\): using (10) the subtracted log from \(J\) is at most \(\log m+\log J+O(1)\), uniformly for \(J\ge1.5L\). This gives the asserted saving with room. Permuting the assigned degrees does not affect this graph event.

Let \(M=\mathbb E[(Z'_n)^2]\). We claim that the entire near contribution is at most \[
 e^{o(n)}\sqrt M . \tag{11}
\] Group by \(|B_0|,|A|\) and use deterministic bounds for the number of second assignments per first. In each group the expected number of possible first assignments is at most \(\mathbb E[Z'_n\mathbf1_{\{(9)\ {\rm possible}\}}]\le\sqrt{M\,\Pr((9)\ {\rm possible})}\) by Cauchy. For positive limiting \(b\), half the graph saving more than covers the multiplicity; for limiting \(b=0\) use probability at most one. A maximizing subsequence among polynomially many sizes proves (11). This is why no uniform finite-size expansion inside a vanishingly small history class is needed.

\subsection*{5. Mixed overlaps and conclusion}\label{aux3-mixed-overlaps-and-conclusion}

The mixed region consists of pairs not near and with hard-centre overlap larger than \(\eta/m\) in some cell, for fixed \(\eta>0\). We show that their expected number is at most \(\exp(n[2S-\Omega(1/m)])\). We include details on the degree averaging because vertex and socket overlaps are different.

Use extensions from §2. At degree \(j\) let \(X^j\) be the limiting overlap of a pair of extensions, normalized to be doubly stochastic. Put \(X=\sum_j f_j(j/d)X^j\), the \textbf{socket} overlap. Its entries differ from the vertex overlap \(\sum_j f_j X^j\) by at most \(\mathbb E|D/d-1|\le d^{-1/2}\). Thus every extension pair has a cell of \(X\) exceeding \(\eta/2\) for large \(m\). Also \(X\) cannot have an entry \(\ge1-\delta/4\) in every row. Such entries would form a permutation, with at most \((\delta/4+d^{-1/2}+o_n(1))n/k\) extension discrepancies in each first colour. Hard vertices of the first becoming soft while retaining the extension colour number at most \([(1+O(L/m))/(2m)+o_n(1)]n/k\) per colour by balance and the second hard-centre counts. This would be a near pair.

For ordinary degree-balanced colouring pairs with \(o(n)\) conflicts the excess rate above \(2s_*\) is at most the mean over rows \(x\) of \(X\), with corresponding \(x^j\), of \[
 -\sum_j f_j D(x^j\|U_k)+\frac d2\sum_i x_i
                 \log\frac{k(m-1+x_i)}{m^2} .
 \tag{12}
\] The same holds over columns. Indeed count the overlaps by degree using vertex multinomials. For the pairing let \(r_a=X_a/k\) and let \(H\) be the symmetric oriented endpoint table, both margins \(r\). Its exponent is \(-(d/2)D(H\|r\otimes r)\) by pairing factorials. In the limit it is supported on pairs differing in both coordinates. Projecting \(r\) onto each allowed row therefore costs at least \(-\sum_a r_a\log[(k-2+X_a)/k]\) in this divergence. This gives (12). Vanishing conflict and balance tolerances are harmless by compactness at fixed \(k\) and the convergent degree tails.

Here are the line estimates used in (12). Relative to \(G_0(x)=-D(x\|U_k)+(d/2)\sum_i x_i\log[k(m-1+x_i)/m^2]\), the additional upper allowance is at most \[
 \sum_i e^h g_d(x_i e^{-h}),\qquad
 g_d(z)=\exp[d(z^{1/d}-1)]-z,
 \tag{13}
\] for every \(h\). This is \hyperlink{proof8}{Appendix A}, (A.1)--(A.3), with \(\sigma=0\). Test entropy at degree \(j\) by \((j/d)\log x_i\), centre the log-sum by \((j/d-1)h\), use \(\log v\le v-1\) and the Poisson generating function. At \(j=0\) the test is zero also at \(x_i=0\), as accounted for by \(g_d(0)=e^{-d}\). For \(\max x_i\le1/3\) take \(h=-\log k\) to get \(O(D(x\|U_k)/k)\); for maximum \(1-u\ge1/3\) take \(h=0\) to get \(O(uL/m+L/m^2)\). For instance \(g_d(z)\le C(1+\log_+ z)(z\log z-z+1)/d\) on \([0,k]\) by Taylor on \(z\ge1\) and by putting \(z=e^{-v}\) on \(z<1\), using \(g_d\le e^{-v/2}v^2/(2d)\) for \(0\le v\le d\) and \(e^{-d/2}\) above. In the second case the maximum contributes \(O(u^2/d)\); among the others \(z\ge m^{-4}\) contributes \(O(z L^2/d)\) and smaller coordinates cost \(O(m^{-4})\) each.

The following upper bounds apply to each line of (12) including its errors.

For a maximum at most \(1/3\) the two upper bounds are \(-.9 L\|x-U_k\|^2\) and \(-.44 k\sum_i(1/k-x_i)_+^2\). When the maximum stays in a compact subinterval of \((0,1)\), \(-c_2 L\) with \(c_2>0\) depending on that interval.

For a maximum \(1-u\ge1/3\), writing \(w\) for the normalized remainder, the bound is \[
 .52/m-c_3 uD(w\|U_m)-.95u\,\mathbf1_{\{mu>16\}},\qquad c_3>0.
\] Indeed the small-line proof uses the decreasing scalar divergence per squared deviation with values \(3\log k+O(1)\) at \(1/3\) and \(k/2\) at \(1/k\), versus a positive term at most \(dk/(2m^2)\) times squared deviation. For the large line write \(x=(1-u,uw)\), permuting entries if necessary. At \(u=0\) take the remainder terms to be zero. Equalizing the last \(m\) entries increases entropy by \(uD(w\|U_m)\). Since the second derivative of \(t\mapsto (d/2)t\log(m-1+t)\) is at most \(d/(m-1)\), the opposite change in the logarithmic term is at most
\[
 \frac{d u^2}{2(m-1)}\|w-U_m\|_2^2
 \le (2/3+o(1))uD(w\|U_m).
\]
Indeed \(D(w\|U_m)\ge (L-1)\|w-U_m\|_2^2\) by evaluating the decreasing scalar ratio at one, and \(u\le2/3\). On the equalized line use \(\log(1-t)\le-t\) and \(d/(2m)\ge L\) to get
\[
 G_0(1-u,uU_m)\le -s_*+u[1-\log(mu)+(1+1/m)uL].
\]
For \(mu\le16\) use \(y(1-\log y)\le1\) and \(s_*\ge1/(2m)-O(L/m^2)\). For \(16/m\le u\le2/3\) the bracket is at most \(-1\) by convexity and its endpoint values. These estimates leave the stated slack for~(13).

For a \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/shared/overlap.md}{short proof using a fixed entropy test}, one can reduce the fixed cutoffs and obtain \(.4/k\) directly from rows. We retain the original two-orientation calculation below.

Consequently (12) is at most \(-.38/k\) in the mixed region. Indeed a maximum in a fixed compact subinterval already suffices as all other lines together contribute at most \(.52 k/m\). Otherwise split both orientations into small lines with maximum below \(\min(\eta/2,1/3)\) and large lines with maximum above \(1-\delta_1\) for a fixed \(\delta_1<\min(\delta/4,\eta/2,1/3)\). The large maxima form a partial permutation of size \(h\) with \(1\le h<k\). If both orientation sums exceeded \(-.38\), apply the small-line deficit bound at the intersections with the opposite large lines, using \((1/k-z)_+^2\ge1/k^2-2z/k\). Summing both orientations gives \[
 -.76<2(.52+.88\cdot16)h/m-.88h(k-h)/k ,
\] where the term \(.88u\) for \(mu>16\) was paid by \(.95u\). This forces \(k-h=O(1)\): for \(h\le k/2\) it first forces \(h=O(1)\) and then fails even for \(h=1\). The initial line bounds also give \(\sum_{\rm large} u(1+D(w\|U_m))=O(1)\). Thus the total mass from large rows to the bounded set of small columns is \(o(1)\) by testing the divergence by \(L/2\) times the indicator of that set. A remaining small column must place nearly unit mass in boundedly many small rows, contradicting the small-line squared-distance bound. This proves the gap.

By (5) and the subexponential multiplicity in §2, the mixed rate is at most \[
 2s_*-.38/k-(\log2)/m+O(L/m^2)
     \le 2S-\Omega(1/m)
 \tag{14}
\] since \(1-\log2<.38\).

\textbf{Second moment.} If (8) of ER II holds for this \(k,d\), then by (11), (14) and ER II §3, \[
 M\le \exp(2nS+o(n))+\exp(o(n))\sqrt M .
\] As \(S>0\) this yields \(M\le\exp(2nS+o(n))\). Cauchy and §3 give \(\Pr(Z'_n>0)\ge\exp(-o(n))\). Every counted assignment has an extension with \(o(n)\) conflicts. By the histogram cost in ER II, this event has subexponential probability in the independent-endpoint model. The transfer at the end of §3 of the main text completes the proof at every smaller density. ER VI proves the required inequality ER II (8).

\clearpage
\phantomsection\hypertarget{proof4}{}
\addcontentsline{toc}{section}{ER IV. Removing the unbounded-degree obstruction in the central estimate}
\markright{\small\sffamily\color{linkink}ER IV / Exceptional degrees}
\kicker{PROOF SUPPLEMENT}
\section*{ER IV. Removing the unbounded-degree obstruction in the central estimate}\label{aux4-er-iv.-removing-the-unbounded-degree-obstruction-in-the-central-estimate}

We retain \hyperlink{proof2}{ER II}, condition on the entire unmarked ordered Poisson tree, and take a joining with the prescribed single laws. This chapter is independent of the small-overlap cutoff. It removes the exceptional stars at \textbf{zero additive error} and supplies a quantitative entropy reserve on their boundary. The remaining bounded-degree star estimates are not asserted here.

Write \(I_v=D(\nu_v\|\pi_v^{\otimes2})\) at a vertex and \(I_e=D(H_e\|\omega_e^{\otimes2})\) on an incident edge, with the conditional laws in ER II (4). They are mutual informations in this fixed tree. Port reversal identifies the values from the two ends. In particular \(I_e\le I_v\). Use \(m=k-1,L=\log m,d=2mL+O(L)\) in the range of ER I.

\textbf{Lemma.} There is a measurable rerooting-invariant vertex set \(C\), determined by the unmarked tree alone, with these properties almost surely for large \(k\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every component \(A\) of \(C\) is finite. Distinct components have graph distance at least five.
\item
  Outside \(C\) all degrees are in \([d-m/100,d+m/100]\) and every incident directed scalar, in either direction, lies in \([.4/m,.6/m]\).
\item
  Writing \(\partial A\) for the edges leaving \(A\), \[
   \sum_{v\in A} I_v-\sum_{e\subset A} I_e
       \ \ge\ m^{-1.1}\sum_{e\in\partial A} I_e .
   \tag{1}
  \]
\end{enumerate}

Consequently the remaining vertices can be partitioned into the outer boundary \(U\) and a bulk \(V\). Each \(u\in U\) is incident to just one edge into \(C\), no two vertices of \(U\) are adjacent, and every vertex of \(V\) has at most one neighbour in \(U\). In proving ER II (8) on the complement it suffices to pay the full internal edge charges there and \((1-m^{-1.1})I_e\) on each edge back to \(C\). Indeed sum (1) by mass transport on the ordered tree, sharing each finite component's sums uniformly over its vertices. Mass transport follows by counting paths and reversing them under the Poisson factorial identity, first at bounded length and then by monotone convergence. All the vertex and edge terms have finite means.

\subsection*{1. Building a finite shield}\label{aux4-building-a-finite-shield}

Call a degree bad when \(|D-d|>m/100\). Put \[
 b(v)=\mathbf1_{\{\rm bad\ degree\}}
     \left\lceil1000(1+\log_m(1+D_v))\right\rceil,\qquad B=1000 .
\] On every directed side compute nonnegative integer scores from the other incoming scores by the rule \[
 s(v\to w)=
 \left[b(v)+\max_{u\ne w} s(u\to v)-1+
       B\,\mathbf1_{\{\#\{u\ne w:s(u\to v)>0\}\ge2\}}\right]_+ .
 \tag{2}
\] Only neighbours are considered; empty maxima are zero. Use the monotone limit from zero boundary, and let \(s(v)\) denote the same rule on \textbf{all} incoming scores. Also use a larger score \(s^+\) obtained by adding \(10\) to \(B\) and to each positive \(b\). Then \(s^+\ge s+10\) wherever \(s>0\), inductively.

Here are moment details. At any fixed \(a>0\) the directed-side expectation \(\mathbb E[m^{a s^+}-1]\) is smaller than \(m^{-N_0}\) for any fixed sufficiently large \(N_0\) (depending on \(a,B\)), once \(m\) is large. For a Poisson variable shifted by any of \(0,1,2\), the expectation of any fixed polynomial in \(m,D\) on bad degrees is superpolynomially small by Chernoff and Cauchy. This absorbs \(m^{a b^+}\) there. If the incoming expectation is \(z\le m^{-N_0}\), at a good degree with exactly one nonzero score the new expectation costs at most \(D m^{-a} z\). For two or more nonzero scores, bound the exponential of the maximum by the sum over positive candidates and choose one further positive score. Independence costs at most \(C D^2 m^{a(B+10)}z^2\) for this term. At a bad degree use the bound \(m^{a(b^++B+10)}(1+D z)\) before averaging. Thus for any fixed \(a>2\), in particular \(a=60\), the induction closes on random directed sides. For smaller exponents use monotonicity from a larger exponent. This proves finiteness on all sides by the same root and path reasoning as ER II.

Initially include all vertices with \(s(v)>0\). Then iteratively include each path of length at most four with both endpoints included. Call the union \(C\). At every stage, for each included vertex \(v\) facing a still excluded neighbour \(w\), one has \(s^+(v\to w)\ge5\). Initially, if the degree itself is not bad, a positive input other than from \(w\) must exist: otherwise \(w\) itself had positive original score. A positive input gives at least ten units of enlarged credit even after one step. At a newly included path, enlarged scores travel from both ends into its interior, losing at most one per step. Each new interior vertex facing any neighbour off the path sees both signals and gets the large bonus in (2). This proves the invariant by considering the as-yet-unincluded subpaths between included endpoints. In particular every vertex of \(C\) has \(s^+(v)>0\) (also directly for new interior vertices).

To see that all enlarged positive components are finite, count simple paths of length \(h\) from the root by Poisson factorial moments. The expected number is \(d^h\), and in the path expectation the vertices have independent off-path branches and degree \(1+\mathrm{Po}(d)\) at the ends, \(2+\mathrm{Po}(d)\) inside. Let \(M_i\) be the maximum enlarged score from off-path neighbours at vertex \(i\) and put \[
 a_i=b_i^+ + (B+10)\mathbf1_{\{M_i>0\}}+M_i.
\] The \(a_i\) are independent there and \(\mathbb E m^{30 a_i}=1+o(1)\) by the moment bound, with Cauchy for the bad-degree factor. Along the path a directed enlarged score is at most \([a_i+\text{preceding score}-1]_+\). In each direction the number of sites with a positive outgoing signal along the path is at most \(\sum a_i\), by summing this workload recursion from zero. A site with positive full score either has \(a_i>0\) or receives a positive path signal. Thus an all-positive path has \(h+1\le3\sum a_i\). Its expected count is at most \(d^h m^{-10(h+1)}(1+o(1))^{h+1}\), tending to zero as \(h\to\infty\). Local finiteness and rerooting prove the claim.

If \(s(v\to w)=0\) then the degree is good and at most one other incoming side has positive score. In the finite-depth scalar iteration from zero such a side with zero score outputs a scalar in \([.4/m,.6/m]\) after at least one update. Indeed all but at most one of its other input scalars are at most \(.6/m\) by induction. Using ER I (9) gives \(\beta=(1+o(1))e^{\pm .011}/(2m)\) as upper and lower bounds, uniformly since the length is \(2mL+O(L)\pm m/100\) up to a bounded shift. The same estimate holds if up to three exceptional inputs are allowed. For \(s(v)=0\) every incoming side has score at most one; such a side still has good degree and at most one positive other input. This proves assertion 2 and the separation follows by closure.

One path property will be used repeatedly. Along any path \(v_0,\ldots,v_h\) ending outside \(C\), sum the original credits \(b(v_i)\) and the bonuses in (2) for the forward scores at \(0\le i<h\). Their sum is at most \(h+1\): the final incoming score at \(v_h\) is at most one, and each update loses at most one. Call a vertex on this path exceptional for the forward step if it receives any of these credits or bonuses. Their count \(g\) is at most \((h+1)/1000\), and \[
 \prod_{\substack{i<h\\\rm bad\ degree}}(1+D_{v_i})\le m^{(h+1)/1000}.
 \tag{3}
\] At a nonexceptional forward step the degree is good and all but at most one off-path incoming scalar lie in the regular band.

\subsection*{2. Entropy of a splitting error in one vertex}\label{aux4-entropy-of-a-splitting-error-in-one-vertex}

We use squared Hellinger distance \(h^2(P,Q)=\sum(\sqrt P-\sqrt Q)^2\le D(P\|Q)\). The following elementary tensorization allowance is enough. Let \(P\) be a product measure on \(j\le3mL\) positions, and \(Q=P(\cdot\mid E)\) with \(P(E)\ge m^{-6}\). Suppose every one- or two-position marginal has density \(1+O(1/m)\) against the corresponding product marginal, uniformly on the support. For arbitrary \(R\ll Q\), \[
 \sum_i h^2(R_i,Q_i)\le C L\, D(R\|Q).
 \tag{4}
\]

Here is a proof. Set \(f_i=(R_i-Q_i)/(R_i+Q_i)\) pointwise with \(0/0=0\), \(V_i=\sum(R_i-Q_i)^2/(R_i+Q_i)\), \(V=\sum V_i\), and \(F=\sum_i(f_i-\mathbb E_Q f_i)\). We have \(h^2(R_i,Q_i)\le V_i\le2h^2(R_i,Q_i)\), \(\mathbb E_R F=V\). By ordinary product entropy tensorization and the Hellinger triangle inequality, \[
 V\le 4(D(R\|P)+D(Q\|P))
     \le4D(R\|Q)+48 L.
\] We may assume \(V\le100 L\). The bounded one- and two-position density errors give \(\mathbb E_Q F^2\le C(1+j/m)V\le C L V\): each diagonal is at most \(V_i\) and each cross term is bounded by \(C\sqrt{V_iV_j}/m\). Under \(P\), \(\operatorname{Var}F\le C V\) and \(|\mathbb E_P F|\le C\sqrt{j V}/m\). Moreover \[
 \mathbb E_P F^2 e^{|F|/2}\le C V e^{C(1+V)} .
\] Indeed centre the independent bounded summands under \(P\); at either tilt \(\pm1/2\) each log mgf, its first derivative in absolute value, and its second derivative are bounded by a constant times its variance, by boundedness. Differentiate the product twice and include the stated mean shift. Thus on \(|F|>A L\), for \(|t|\le1/4\), \(\mathbb E_Q[F^2 e^{|tF|}\mathbf1_{\{|F|>A L\}}]\le C V\) by \(P(E)^{-1}\le m^6\) and a sufficiently large fixed \(A\). On the complementary event use the second-moment bound at \(t=c/L\) with sufficiently small fixed \(c\). Taylor's formula gives \(\log\mathbb E_Q e^{tF}\le C' t^2 L V\) with \(C'\) bounded for \(c\le1/A\). The entropy test \(tF\) proves (4).

In the tree, fix an entering parent-edge state in one replica. If the output toward the parent is \(y\), the other inputs are independent with their given scalars, conditioned on having centre \(y\); the letter from the parent adds no further condition on them. For \(y\) hard, first condition each input to avoid \(y\), then ask that all other letters occur. At a good degree with at most three out-of-band scalars this event has probability \(1-O(1/m)\) even after prescribing two positions, by a union bound. For \(y=*\) the event of at least two missing colours has probability \(\Theta(m^{-2})\). Prescribing up to two positions changes the event probability relative to omitting those positions by a factor \(1+O(1/m)\): given at least two missing colours in the remaining inputs, a uniformly selected missing pair is symmetric, so it avoids the prescribed hard letters with probability \(1-O(1/m)\). These estimates also hold if no parent is given and the inputs are simply conditioned on validity (use a single symmetric missing colour). Consequently (4) applies to the two-replica product conditional law in every such vertex, including a root with no parent. This assertion requires no lower bound on the exceptional input probabilities.

\subsection*{3. Transmission through consecutive vertices}\label{aux4-transmission-through-consecutive-vertices}

Order a single incident state as \((x,y)\), with \(x\) coming from the preceding vertex and \(y\) sent back by the current vertex. The one-step kernel \(K\) in the reference law sends this to \((x',y')\) towards the next vertex in the same convention. Its second output \(y'\) has distribution depending only on \(y\). At a nonexceptional step the total variation distance of \(y'\) as \(y\) changes is \(O(1/m)\). Indeed §2 gives the one-position estimate, allowing for conditioning to avoid one forbidden letter of mass at most \(1/k\).

With \(y\) fixed, the variation in the full output law as \(x\) changes is \(O(1/m)\). Couple the other inputs identically. At hard \(y\), a change can matter only when \(y'\) is the unique occurrence of a colour specified by one of the two possible \(x\)'s. Its probability is at most \(C/m\) even without requiring uniqueness. At \(y=*\), removing \(y'\) leaves at least two missing letters. To cause a change, one of the specified \(x\)'s must be in a missing pair when just two letters are missing after this removal. The event of centre \(*\) of the original other inputs is colour symmetric, so that probability is \(O(1/m)\).

For a stochastic kernel \(K\) write \(\delta(K)\) for the maximum total variation distance between its rows on supported inputs. Along \(s\ge1\) consecutive nonexceptional steps, \[
 \delta(K_1\cdots K_s)\le (C/m)^{s-1}
 \tag{5}
\] with an absolute \(C\). Indeed variation of the second marginal contracts by \(C_0/m\) each step. The full variation at the next step is at most the preceding second-marginal variation plus \(C_0/m\) times the preceding full variation: couple the second coordinates maximally, with full equality also maximal inside their common mass. Iteration gives at most \((s+1)(C_0/m)^{s-1}\), absorbed in (5) for \(s\ge2\); for \(s=1\) use one. Across \(g\) arbitrary exceptional steps in a path of \(s\) transitions this gives the upper bound \((C/m)^{\max(0,s-1-2g)}\) by splitting into runs.

We use two consequences for a pair of replicas. For any \(P,Q\) one has \(h^2(PK,QK)\le\delta(K)h^2(P,Q)\). Indeed every divergence \(\sum(P-tQ)_+-(1-t)_+\) contracts by this factor: separate the positive and negative parts of \(P-tQ\) and use the row variation bound on their normalized images. Integrating with the nonnegative second derivative of \((\sqrt t-1)^2\) gives the assertion (or approximate the convex function by broken lines). For two couplings of the \textbf{same fixed single marginals}, therefore, \[
 h^2(PK^{\otimes2},QK^{\otimes2})
       \le\delta(K)^2 h^2(P,Q).
 \tag{6}
\] Apply the contraction in the first coordinate conditionally on the second, whose marginal agrees; then in the second conditionally on the resulting first, whose marginal also agrees.

At just one ordinary step, (5) by itself would be too wasteful. For arbitrary inputs \(P,Q\) on the pair of port states, let \(P_{yy},Q_{yy}\) be the distributions of both second coordinates. Then \[
 h^2(PK^{\otimes2},QK^{\otimes2})
 \le C h^2(P_{yy},Q_{yy})+\frac C m h^2(P,Q).
 \tag{7}
\] Keep the two second coordinates as extra outputs. Given them, the two-coordinate channel from the remaining letters has row variation \(O(1/m)\) by the fixed-\(y\) variation bound above and the product coupling. Decompose the joint squared Hellinger distance into the marginal squared Hellinger plus the conditional squared Hellingers weighted by the geometric means of the marginal masses. Apply the conditional contraction and then drop the extra outputs, proving (7).

\subsection*{4. Summing the splitting errors}\label{aux4-summing-the-splitting-errors}

Root a finite component \(A\) arbitrarily. At its root put \(J_v=I_v\), and elsewhere let \(J_v=I_v-I_{e_{\rm in}}\) for the edge entering from its parent. These are nonnegative and sum to the left side of (1). At a nonroot vertex, \(J_v\) is the conditional KL divergence of the two words, given the entering port pair, from the two independent reference words with these entering ports. At the root use the unconditional formula.

For any child edge \(e\) (including an exit edge) let \(P_e\) be its actual pair law and \(P_e^-\) the law obtained from the actual entering pair distribution by propagating the independent reference kernels at \(v\) (at the root, simply the product reference law). Both have the prescribed single marginals. By projection and (4), \[
 \begin{aligned}
 h^2(P_e,P_e^-)&\le J_v,\\
 \sum_{e\ {\rm child}} h^2((P_e)_{yy},(P_e^-)_{yy})&\le C L J_v
          &&\text{at a good vertex as in §2}.
 \end{aligned} \tag{8}
\] For the second line, \(y\) on a child edge is exactly the child's letter entering the current word. Apply (4) conditionally on the entering pair and use joint convexity to average.

For any exit edge, telescope from the actual law to the product reference by propagating each local difference \(P_e\) versus \(P_e^-\) forward along the path by the product kernels. This is an exact telescoping of \textbf{single-edge laws} and uses no Markov assumption on the joining. Apply the Hellinger triangle inequality, then weighted Cauchy with weights \(2^{-h}\), where \(h\) is the number of edges from the splitting vertex to the outside endpoint. Thus its squared Hellinger distance is at most the sum of \(2^h\) times the propagated squared distances. The external edge has both scalar parameters in the regular band; every positive single port has mass \(\ge c_0/m^2\). Hence \(I_e\) there is at most \(C L\) times the squared Hellinger distance, by the bounded log likelihood ratio of any probability to this product reference and the scalar inequality \(x\log x-x+1\le C(1+\log_+x)(\sqrt x-1)^2\).

Sum these bounds over all exits by the splitting vertex \(v\). For \(h=1\) there are at most \(3mL\) children by (3) and the degree rule, so the unweighted Hellinger sum is \(O(mL)J_v\). For \(h=2\) both vertices traversed receive no degree credit or bonus. At \(v\) all but at most two incoming scalars are in band, because the forward score sees at most one positive input. Apply (7) with (8), allowing at most \(3mL\) choices for the second edge per first. This costs at most \[
 C mL\left[LJ_v + m^{-1}(3mL)J_v\right]=O(m L^2)J_v.
\] This one-step treatment avoids paying a spurious factor of the branching degree.

For \(h\ge3\) there are at most \((3mL)^h m^{(h+1)/1000}\) such paths from a fixed vertex. Indeed each has at least the reciprocal of this quantity as probability under choosing a uniform child at each step by (3), with paths stopped at exit. By (5)--(6) with \(h-1\) transitions each costs at most \[
 (C/m)^{\,2h-4-4(h+1)/1000} J_v .
\] Thus even with the \(2^h\) weights and the final factor \(C L\), their sum is at most \(m^{1.05}J_v\) for sufficiently large \(m\): the first term has power \(m^{1.02}\) times a power of \(L\) and the geometric ratio tends to zero. Including \(h=1,2\) bounds the total by \(m^{1.1}J_v\). Sum over \(v\) to prove (1). \(\square\)

\textbf{What is left.} Outside \(C\), the vertex-specific fields are all in a constant-width band on scale \(1/m\) and the degrees are regular up to \(\pm m/100\), not exactly equal. A vertex in \(U\) can condition on its designated edge and subtract its full mutual information by the chain rule, retaining the \(m^{-1.1}I_e\) reserve of (1). In particular one must not simply discard an exceptional positive fraction or assume a uniform positive lower bound on every cavity letter probability throughout the Poisson tree.

\clearpage
\phantomsection\hypertarget{proof5}{}
\addcontentsline{toc}{section}{ER V. The low-overlap budget, with the full unmarked tree retained}
\markright{\small\sffamily\color{linkink}ER V / Conditional information}
\kicker{PROOF SUPPLEMENT}
\section*{ER V. The low-overlap budget, with the full unmarked tree retained}\label{aux5-er-v.-the-low-overlap-budget-with-the-full-unmarked-tree-retained}

In the setting of \hyperlink{proof2}{ER II} and \hyperlink{proof4}{ER IV}, we prove the global estimates needed for the low-overlap inequality, leaving local word expansions to ER VI. The proof below keeps the variation between sockets. With identical sockets its finite tests also apply to the regular model. In particular the entries below are conditional on the \textbf{entire} unmarked tree, not just on a vertex degree. All constants in \(\lesssim\) are independent of \(m\); \(\preceq\) permits an additional fixed power of \(1+L\), \(L=\log m\). Both permit dependence on fixed small parameters once chosen.

\subsection*{1. The integral convention and prices}\label{aux5-the-integral-convention-and-prices}

Write \(\int_V f\) for the expectation of a function at a random root, with the indicator that the root lies in the bulk \(V\) of ER IV; similarly for the boundary \(U\). An integral over edges counts each such edge once, i.e.~half the expected sum over root incidences with the symmetric integrand. For oriented integrands use the expected sum at the specified endpoint; these conventions agree by reversal. The scalar \(u_{v\to w}\) belongs to \([.4/m,.6/m]\) on every edge touching \(V\cup U\); their degrees are \(2mL+O(m)\). A bulk vertex touches at most one boundary vertex; a boundary vertex touches exactly one core vertex and otherwise only bulk vertices. Call edges \(VV,VU\) internal for this chapter. Assume \[
 \mathcal F\ge0,\qquad
 \max_{a\ {\rm hard}}\mathbb E r^0_a\le\eta/m .
 \tag{1}
\] Here \(\mathcal F\) is ER II (4), \(r^0\) the actual conditional law of the pair of centres. A label \(a=(a_1,a_2)\) is hard if both symbols are colours; otherwise it is soft. The small constant \(\eta\) will be chosen later.

At incidence \(i=(v,w)\) let \(a\) denote the output pair from \(v\), \(b\) the input pair. Write \(p_i=(1-u_{w\to v})/k\), \(\theta_i=\vartheta_{u_{w\to v}}\), \(l_{i,a}=(1-p_i)^{2-s(a)}\), where \(s(a)\) counts wildcards, and \(q_i=q(u_{v\to w},u_{w\to v})\). Let \(i'\) denote the opposite incidence. At the two-copy reference port the probability is \[
 H^\circ_i(a,b)=\mu_i(a)P^0_{i,a}(b),\quad
 P^0_{i,a}(b)=\mathbf1_{a\sim b}\theta_i^{\otimes2}(b)/l_{i,a},\quad
 \mu_i(a)=\theta_{i'}^{\otimes2}(a)l_{i,a}/q_i^2 ,
 \tag{2}
\] where compatibility is coordinatewise. The actual table is \(H_i(a,b)=r_i(a)h_{i,a}(b)\); in the opposite orientation both tables transpose. Write \(\mu^0\) for the product centre law at \(v\). All \(\mu_i(a),\mu^0(a)\) are comparable to \(m^{-2}\) on these vertices, by (2) and ER I (9) at \(2mL+O(m)\) with inputs in band. Define \[
 \begin{gathered}
 \delta_i=r_i-\mu_i,\quad \delta^0=r^0-\mu^0,\qquad \xi_i=\delta_i-\delta^0,\\
 W_{i,a}(b)=P^0_{i,a}(b)r_{i'}(b)/\mu_{i'}(b),\quad
 e_{i,a}=\sum_b(\sqrt{h_{i,a}(b)}-\sqrt{W_{i,a}(b)})^2,\quad
 e_i=\sum_a r_i(a)e_{i,a}.
 \end{gathered}
\] On zero rows use normalized \(W\) for \(h\). We have \[
 r_i(a)W_{i,a}(b)=J_i(a,b)r_i(a)r_{i'}(b),\qquad
 J_i(a,b)=\frac{\mathbf1_{a\sim b} q_i^2}{l_{i,a}l_{i',b}} .
 \tag{3}
\] Thus \(e_i=e_{i'}\), each \(W\) has mass \(1+O(1/m)\) and its one-letter marginals are bounded by \(C/m\) by the fixed single-copy laws. All the \(\delta\) tables have zero row and column sums. Write \(D_i=D(r_i\|\mu_i)\), \(D_0=D(r^0\|\mu^0)\) locally, and keep \(I_v,I_e\) of ER IV. Set \[
 \begin{split}
 A&=\int_V D_0,\qquad B=\int_U I_{\text{edge into the core}},\\
 E&=\int_{VV}e_i,\qquad F=\int_{VU}e_i,\qquad
 \tau=m^{-1.1},\quad \lambda=m^{-.7},\\
 \mathcal D&= A+\tau B+E+\lambda F .
 \end{split} \tag{4}
\] There is an important auxiliary price \(K=\int_V K_v+\int_U K_v\). On \(V\) subtract from \(I_v\) the information \(D_{j'}\) of the input pair on its unique edge \(j\) to \(U\) if present; otherwise subtract nothing. On \(U\) subtract from \(I_v\) the full \(I_e\) of its core edge. Thus \(K_v\ge0\) by projection. We will prove \[
 K\preceq m^{1.1}\mathcal D,\qquad
 \int_U I_v\le B+K .
 \tag{5}
\]

\subsection*{2. Measuring port changes after subtracting the exceptional input}\label{aux5-measuring-port-changes-after-subtracting-the-exceptional-input}

By decreasing scalar divergence per squared deviation, with reference masses of order \(m^{-2}\) and actual masses at most \(C/m\), \[
 \|\delta_i\|_2^2\lesssim D_i/(mL),\qquad
 \|\delta^0\|_2^2\lesssim D_0/(mL).
 \tag{6}
\] We use Euclidean norm on tables; a hard subscript restricts to the colour--colour block. The comparison \[
 D_i\lesssim D_0+m^2\|\xi_i\|_2^2
 \tag{7}
\] holds entrywise, by comparing the actual deviations. Indeed for \(f(z)=(1+z)\log(1+z)-z\) on \(z\ge-1\) and a positive bounded ratio \(b\) bounded away from zero, \(f(x)\lesssim f(y)+(x-by)^2\): if \(|x|>2b|y|\) use \(f(x)\le x^2\), otherwise compare on bounded intervals and at positive infinity.

For \(v\in V\) write \(D_*=D_{j'}\) if it has a boundary input, zero otherwise. We claim \[
 \begin{aligned}
 \sum_i\|\xi_i\|^2&\lesssim (m^2 L)^{-1}K_v+(d/m^5)D_*,\\
 \sum_i\|(\xi_i)_{\rm hard}\|^2&\lesssim m^{-3}K_v+(d/m^6)D_* .
 \end{aligned} \tag{8}
\] Here and below sums at \(v\in V\) include its possible boundary incidence.

Let \(P\) be the product reference on the two words; let \(P^*\) replace just the marginal of the input pair at \(j\) by its actual one, leaving the conditional law unchanged. Without \(j\) use \(P^*=P\). Then \(D(\nu_v\|P^*)=K_v\), and both single laws under \(P^*\) are unchanged. At a word pair define \(Z_{i,a}=\mathbf1_{\{X_i=a\}}-\mathbf1_{\{C=a\}}\), using the pair of outputs and the pair of centres. A change in one replica occurs only at a singleton colour of a hard centre. Let \(J\) count changes in one replica. For any fixed \(r\), \[
 \mathbb E(J)_r\le C_r(L/m)^r,\qquad
 \Pr(\text{change at }i)\le C/m^2 .
\] Indeed given a hard centre, condition inputs to avoid it; the all-hit event costs a bounded factor. Prescribing \(r\) singleton colours and their positions and avoiding them elsewhere gives the factorial estimate since each prescribed colour is avoided with probability \(O(m^{-2})\). At a fixed position expose its input first. The one-position bound and the bound \(C/m\) for any centre symbol remain true given one specified input letter (including this position): the other positions still have the same avoidance estimates, and the probability of validity is comparable to \(1/m\) uniformly. For a prescribed hard centre \textbf{and} change there the bound is \(C/m^3\). For a soft centre the \(C/m\) bound uses the two-miss probability before conditioning, as in ER I.

For the contribution of \(P^*-P\) to the expectations of the \(Z_{i,a}\), condition on that specified input pair. The sum of absolute entries at any \(i\) is \(O(m^{-2})\) under this conditioning and each hard cell is \(O(m^{-4})\) by conditional independence. Each remaining cell is \(O(m^{-3})\): if a change occurs, the other replica must have a specified output or centre symbol of conditional probability \(O(1/m)\), independently. Hence the Euclidean squared bounds are \(O(m^{-5})\) overall and \(O(m^{-6})\) on the hard block. Multiply by \(O(D_*)\) by Pinsker and sum over \(i\).

For \(\nu_v-P^*\) use the following Gram observation. For nonnegative measure \(R\), the matrix \(\int ZZ^\top\,dR\) has operator norm at most \(\max_{i,a}\int |Z_{i,a}|\,2(J_1+J_2)\,dR\), by absolute row sums. Clipping \(J_1,J_2\) at ten costs \(o(m^{-5})\) under either measure by the factorial estimates. Thus under either measure the norm is \(O(m^{-2})\), and \(O(m^{-3})\) on the hard block since a change to or from that cell requires a specified hard centre and change. Under \(P^*\) the \textbf{full} bound improves to \(O(m^{-3})\) as well: condition on the distinguished input pair; besides a change in one replica a specified centre or output in the other is required, of probability \(O(1/m)\) independently. On \(\nu_v/P^*\le\sqrt m\) the squared norm of the expectation difference is therefore \(O(m^{-5/2}K_v)\) by factoring the square-root difference and using the Gram bound for the sum of the laws. On the complementary set both masses total \(O(K_v/L)\) by the scalar entropy integrand; ordinary Cauchy with the unrestricted Gram bound gives \(O(K_v/(m^2 L))\). For the hard block the unrestricted Hellinger argument suffices. This proves (8).

\subsection*{3. Closing the auxiliary estimate}\label{aux5-closing-the-auxiliary-estimate}

On an internal edge use \(i\) at a bulk endpoint. The entropy identity and a bound are \[
 \begin{split}
 I_e&=D_i+D_{i'}+\sum_{a,b} H_i(a,b)\log\frac{h_{i,a}(b)}{W_{i,a}(b)},\\
 I_e-D_i-D_{i'}&\le C L e_i+
          |\langle\delta_i,J_i\delta_{i'}\rangle|+O(m^{-30})D_0(v).
 \end{split} \tag{9}
\] Indeed the total mass of \(r_i W_i\) is \(1+\langle\delta_i,J_i\delta_{i'}\rangle\); the two linear terms vanish by the reference margins. Use \(z\log z-z+1\lesssim(1+\log_+ z)(\sqrt z-1)^2\) with \(z=h/W\le C/r_i(a)\) on actual support by (3). Rows \(r_i(a)<m^{-40}\) cost at most \(O(m^{-38} L)\) altogether by summing \(r_i(a)\log(C/r_i(a))\) and their reference masses. If there is such a row, \(D_0(v)\gtrsim m^{-2}\): the centre mass of a label exceeds its port mass by at most \(C/m^3\), since a loss requires a specified hard centre colour and a change. The double wildcard loses nothing.

On zero-margin tables the pairing in (9) satisfies \[
 \left|\langle\delta_i,J_i\delta_{i'}\rangle-
           \langle(\delta_i)_{\rm hard},(\delta_{i'})_{\rm hard}\rangle\right|
 \lesssim m^{-1}\|\delta_i\|\|\delta_{i'}\|.
 \tag{10}
\] Indeed each single-letter tensor factor, modulo terms constant in a row or column, is a negative multiple \(1+O(1/m)\) of the hard diagonal plus \(q_i v_i v_{i'}^\top\) with \(v_i(t)=(1-p_i\mathbf1_{t\ne *})^{-1}-1\), of squared norm \(O(1/m)\). This is direct expansion of (3).

By ER IV and (1), \[
 K+\tau B\le \int_{VV}I_e+\int_{VU}(I_e-D_{i'}),
 \qquad i'\ \text{at }U\text{ on the second integral}.
\] In (9) the unremoved \(D_i\) prices are all at \(V\). Summing (7)--(8) gives \[
 \int_V\sum_i D_i\lesssim
 d A+K/L+(d/m^3)\int_V D_* .
 \tag{11}
\] Here \(\int_V D_*\le C d\int_U I_v\le C d(B+K)\) so the final term is \(O(d^2/m^3)(B+K)=o(1)(B+K)\).

For the pairings in (9) use (6), (10), first with the ordinary quadratic bound on \(VV\), and on \(VU\) with \(\epsilon\|\delta_{i'}\|^2+C_\epsilon\|\delta_i\|^2\) where \(i'\) lies at \(U\). Since \(\int_U\sum_{i'}\|\delta_{i'}\|^2\lesssim B+K\) by (6) and degree size, choose \(\epsilon\) small and then \(m\) large. Absorbing the \(K\) terms in (11) proves \[
 K\lesssim d A+L(E+F)+ B .
\] This gives (5). Useful consequences are \[
 \begin{array}{ll}
 \displaystyle\int_V\sum_i\|\xi_i\|^2\preceq m^{-.9}\mathcal D,&
 \displaystyle\int_V\sum_i\|(\xi_i)_{\rm hard}\|^2\preceq m^{-1.9}\mathcal D,\\
 \displaystyle\int_V\sum_i\|\delta_i\|^2\preceq\mathcal D,&
 \displaystyle\int_U\sum_{i\ \rm internal}\|\delta_i\|^2\preceq m^{1.1}\mathcal D .
 \end{array}\tag{12}
\] In particular the sum in the lower left restricted to \(i\) going to \(U\) is \(\preceq m^{-.9}\mathcal D\) since there is at most one such incidence per \(v\).

\subsection*{4. Averaging a tree-dependent field without imposing pointwise low overlap}\label{aux5-averaging-a-tree-dependent-field-without-imposing-pointwise-low-overlap}

For two finite-dimensional vector fields \(f,g\) of the \textbf{whole unmarked ordered tree} rooted at a vertex, square-integrable and supported on degrees \(\le2d\), we have \[
 \left|\mathbb E\sum_{w\sim v}\langle f(T_v),g(T_w)\rangle
      -d\langle\mathbb E f,\mathbb E g\rangle\right|
   \le C\sqrt d\,\|f\|_{L^2}\|g\|_{L^2}.
 \tag{13}
\] See \hyperlink{proof7}{Alternating reveals across one edge} for a direct proof, with \(C=2\sqrt2+3\) for \(d\ge1\). Reveal one extra layer of the two half-trees in turn. At each reveal the change on the opposite side is a single-branch increment. At the root these increments are orthogonal across sockets and rounds, so summing them costs no degree factor. This proves (13) independently of any graph event under the planted law. In particular conditional distributions in a joint local limit define such fields: re-rooting the conditional laws is consistent almost surely by disintegration of the directed-edge reversal identity.

We claim \[
 \int_{VV,VU}\langle\delta_i,J_i\delta_{i'}\rangle
       \ \le\ C\eta A+o(\mathcal D).
 \tag{14}
\] For \(VV\), (10) and (12) allow replacement by the hard-block dot product of the two centre deviations at cost \(o(\mathcal D)\) by Cauchy. Apply (13) with the field \(\mathbf1_V(\delta^0)_{\rm hard}\). The fluctuation is \(O(\sqrt d/(mL))A\) by (6). For the mean table, compare the two subprobabilities \(\mathbb E[\mathbf1_V r^0]\) and \(\mathbb E[\mathbf1_V\mu^0]\): the sum of their scalar divergences is at most \(A\) by convexity, the reference entries are \(O(m^{-2})\) and the hard actual entries at most \(\eta/m\). Consequently its hard squared norm of the difference is at most \(C\eta A/(mL)\) by the same decreasing ratio as (6), with \(C\) independent of small fixed \(\eta\) for sufficiently large \(m\).

For \(VU\) first discard the error in (10) and replace the bulk hard block by its centre deviation. This costs \(o(\mathcal D)\) by (12), since the relevant powers are \(-1+(-.9+1.1)/2\) and \((-1.9+1.1)/2\). For the remaining cross term, on the bulk end use the entropy test against the boundary deviation \(z=(\delta_{i'})_{\rm hard}\) extended by zero. Coordinatewise \(|z|\lesssim1/m\), so for each fixed \(\epsilon>0\), \[
 \langle\delta^0,z\rangle\le\epsilon D_0+C_\epsilon m^{-2}\|z\|^2 .
\] This follows by the exponential test \(z/\epsilon\) and the reference cell masses. There is at most one charge at each bulk vertex; (12) makes the second term \(o(\mathcal D)\). Send \(\epsilon\) to zero. This proves (14).

\subsection*{5. The test and its global budget}\label{aux5-the-test-and-its-global-budget}

Choose a fixed small \(\kappa>0\) and put \(f_\rho(x)=1+\rho(x-1)/(x+1)\), with \(\rho=\kappa\) or \(\lambda\). At each internal incidence write \(x=h/W\) on positive \(W\); \((a,b)\) will always indicate the row and target at that incidence. Define \(M_{i,a}(b)\) by its multiplier on \(W\): \[
 \begin{array}{c|c}
 \text{case}&M/W\\ \hline
 VV,\ a,b\text{ hard}&(1-\kappa)\sqrt x+\kappa(1+x)/2\\
 VV,\ a\text{ soft}, b\text{ hard}&f_\kappa(x)\\
 VV,\ a\text{ hard}, b\text{ soft}&x/f_\kappa(x)\\
 VV,\ a,b\text{ soft}&\sqrt x\quad\text{before capping}\\
 VU,\ \text{source in }U&f_\lambda(x)\\
 VU,\ \text{source in }V&x/f_\lambda(x).
 \end{array} \tag{15}
\] Set \(M=0\) on zero \(W\). A row of zero actual mass may always be set to \(W\). In the soft--soft case on positive rows, cap either entry \(M\) at \(P_*/m\), \(P_*=L^{10}\), increasing its opposite entry to keep their product fixed. This is possible: the original product is \(J_i(a,b)H_i(a,b)\le C/m^2\) since either single-copy port state has such a probability bound. Thus at most one cap is needed. Finally on any \(VV\) row with \(r_i(a)<m^{-40}\) replace its test by \(M=W\). Put \(M^+_{i,a}=\sum_b M_{i,a}(b)\) and \(g_{i,a}=M_{i,a}/M^+_{i,a}\). All row masses are bounded above and below by positive constants. On the first line the \(\kappa W/2\) part on hard targets suffices; on soft rows use the hard-target part. On \(VU\) use the bounded factors relative to \(W\) or to \(h\). The upper bound follows from \(M\lesssim W+h\) also after the cap, as checked next.

At an edge the two values of \(x\) agree by (3). Before the tiny-row replacements, on compatible cells with both row masses positive, the two multipliers have product at least \(x\) and their sum is at most \[
 1+x-c\rho(\sqrt x-1)^2 ,
 \tag{16}
\] where \(\rho=\kappa\) for \(VV\) and \(\lambda\) otherwise. For the complementary pair this follows from \(1+x-f_\rho(x)-x/f_\rho(x)=\rho(x-1)^2[1-\rho/(x+1)]/[(x+1)f_\rho(x)]\). For the two symmetric choices use arithmetic versus geometric means. For the cap, activation implies \(x\ge c P_*^2\) as \(W\le C/m\). The increased opposite entry equals \(J H m/P_*\), at most \(C h_{\rm opposite}/P_*\) by \(r_{\rm opposite}\le C/m\). Therefore the sum of multipliers is at most \(2\sqrt x+C x/P_*\), giving (16) as well. In particular entrywise \[
 |\sqrt M-\sqrt W|\le C|\sqrt h-\sqrt W|
 \tag{17}
\] including the capped and replaced cases. Tiny-row replacements incur total errors \(o(A)\) after integration in both the expected log multipliers and the row masses: apply the tiny-row estimate in (9) to the removed upper log factors \(\le C+\log(1+x)\) and to the bounded masses. Only positive actual support needs a logarithm.

At a bulk vertex condition the product star law on the centre pair; at a boundary vertex condition it instead on the entire pair of ports into the core. Denote the conditioning label by \(p\), its actual law by \(\sigma_v\), its reference law by \(\sigma_v^\circ\), and set \[
 G_{v,p}
 =\mathbb E_{\pi_v^{\otimes2}}\left[
   \prod_{i\ {\rm internal}}\frac{g_{i,X_i}(Y_i)}{P^0_{i,X_i}(Y_i)}
                    \ \middle|\ p\right].
 \tag{18}
\] The Gibbs inequality, (1), and ER IV (1) give \[
 0\le\mathcal F\le -A-\tau B+
      \int_{V\cup U}\sum_{i\ {\rm internal},a} r_i(a)\log M^+_{i,a}
       +\int_{V\cup U}\sum_p\sigma_v(p)\log G_{v,p}
       +o(A).
\] Indeed the unnormalized log test \(\log(M/P^0)\) summed over both ends has expectation at least \(I_e\) by (3) and the product rule in (15) before replacement. The integrated loss after replacement is \(o(A)\) by (9), as above. The conditioning costs \(A\) on \(V\) and \(B\) on \(U\), of which only \((1-\tau)B\) is needed for the core edges after ER IV. Use \(\log z\le z-1\), then (16) weighted by \(r_i W_i\) and summed over the two ends. The mass contribution is bounded by (14) minus \(c_\kappa E+c\lambda F\). We obtain \[
 0\le\mathcal F\le -(1-C\eta)A-\tau B-c_\kappa E-c\lambda F
          +\int_{V\cup U}\sum_p \sigma_v(p)\log G_{v,p}
          +o(\mathcal D).
 \tag{19}
\] The coefficient \(C\) of \(\eta\) is absolute. The \(VU\) orientation in (15) makes the interior tests at a boundary vertex very close to \(W\) at the price of the smaller gain \(\lambda F\).

\subsection*{6. Aggregated sizes needed for the word expansions}\label{aux5-aggregated-sizes-needed-for-the-word-expansions}

In the rest of this chapter let \(j_v\) be the number of internal sockets, so \(j_v=2mL+O(m)\). An overline denotes their uniform average, inserting zeros when a subcollection is specified. Define \[
 S_v=m\left(\overline{\|\delta_{i'}\|}\right)^2.
\] Do not confuse this local squared size with the exponent \(S(d)\). By (12), using the single possible boundary neighbour separately on \(V\), \[
 \int_V S_v\preceq m^{.1}\mathcal D,\qquad
 \int_U S_v\preceq m^{-.9}\mathcal D.
 \tag{20}
\] In fact the bulk--bulk part costs \(Cm/d\) times the squared table sum, the special neighbour costs \(Cm/d^2\) times the opposite sum on \(U\), and at \(U\) one uses the \(Cm/d\) bound on the special subset of incidences at \(V\).

For \(v\in V\) put \(e_a^{\rm av}=\overline{\mathbf1_{VV}e_{i,a}}\), \(e^*_a=e_{j,a}\) for the special incidence \(j\) to \(U\) (zero if absent). For \(v\in U\) put \(e_a^{\rm av}=\overline{e_{i,a}}\). Use the row size \[
 b_a^2=
 \begin{cases}
 S_v+ e_a^{\rm av}+(m/j_v^2)e^*_a,&v\in V,\\
 S_v+\lambda^2 e_a^{\rm av},&v\in U.
 \end{cases}
 \tag{21}
\] These are uniformly bounded, by (6) or the marginal caps. The following estimates apply on \(V\): \[
 \begin{array}{ll}
 \displaystyle\int_V\sum_a(\mu^0_a+r^0_a)b_a^2
       \preceq m^{.1}\mathcal D,&
 \displaystyle\int_V\sum_{a\ {\rm soft}}r^0_a b_a^2
       \preceq m^{-.3}\mathcal D,\\
 \displaystyle\int_V\sum_a(\mu^0_a+r^0_a)e_a^{\rm av}
       \lesssim A+E/d,&
 \displaystyle\int_V\sum_a(\mu^0_a+r^0_a)e_a^*
       \lesssim A+F .
 \end{array}\tag{22}
\] Indeed \(\mu^0_a\lesssim r_i(a)\) unless \(r_i(a)<c_0/m^2\) for a sufficiently small fixed \(c_0\), in which case that cell costs \(\Omega(m^{-2})\) in \(D_0\) since \(r^0_a\le r_i(a)+C/m^3\). Moreover for any incidence \(\sum_a r^0_a e_{i,a}\lesssim e_i+D_0/m\): in the small cells use the same loss bound for the extra mass. Thus in the soft sum the \(S_v\) term gets an extra \(O(1/m)\) factor, the average error costs \(O(E/d+A/m)\), and the special error \(O(m(F+A/m)/d^2)\). These give (22).

At \(U\) write \(p=(x,y)\) with \(x\) the output pair toward the core. Its distribution \(\rho\) under either \(\sigma_v\) or \(\sigma_v^\circ\) has each single marginal bounded by \(C/m\). Then \[
 \int_U\sum_a(\mu^0_a+\rho_a)b_a^2\preceq m^{-.3}\mathcal D .
 \tag{23}
\] The same estimate holds if \(\rho\) is replaced by any subprobability with all entries bounded by \(C/m^2\). Indeed \(\rho_a\lesssim\mu^0_a\) except for cells charged by the divergence of \(\rho\) from its product reference, at most the core-edge \(I_e\). Compare \(\mu^0\) to each internal \(r_i\) as for (22), with \(D_0\le I_v\). The integrated average error with these weights is at most \(C(F/d+B+K)\); multiply by \(\lambda^2\) and apply (20).

\subsection*{7. Row norms and the list of exceptions}\label{aux5-row-norms-and-the-list-of-exceptions}

Let \(v_{i,a}=g_{i,a}-P^0_{i,a}\); superscripts \((1),(2)\) indicate signed one-coordinate marginals. For each fixed row \(a\), \[
 m\Big[
  \sum_{t,u\in[k]}(\overline{|v_{i,a}(t,u)|})^2+
  \sum_{r=1,2}\sum_{t\in[k]}(\overline{|v^{(r)}_{i,a}(t)|})^2
 \Big]\le C L^{10} b_a^2 .
 \tag{24}
\] The averaged \(g\) marginal of every \textbf{hard} letter is at most \(C L^{10}/m\), including on masked rows. For wildcard marginals and individual cells involving wildcards, the averaged absolute perturbation is bounded by \[
 \begin{cases}
 C\big(b_a/\sqrt m+e_a^{\rm av}/P_*+\sqrt{e_a^*}/j_v\big),&v\in V,\\
 C b_a/\sqrt m,&v\in U .
 \end{cases}\tag{25}
\] The absolute joint mass perturbation averaged over sockets is at most \(C(1+L)^6\sqrt m\, b_a\), by (24) and Cauchy on hard cells, using row sums to recover the mixed cells, and (25).

Here is the verification. First compare normalized \(W\) with \(P^0\). Before normalization their difference is the restriction of \(J_i(a,\cdot)\delta_{i'}\) to allowed labels, using (3) in the sense \(W=J_i(a,\cdot)r_{i'}\). A first marginal difference at letter \(t\) is bounded by \(C(|\delta_{i'}(t,a_2)|\mathbf1_{\{a_2\ne *\}}+m^{-1}|\delta_{i'}(t,*)|)\) by zero row sums, and similarly for the second. The normalizing difference is bounded by \(C\|\delta_{i'}\|\) by applying both zero sums (the two exclusions each remove at most one hard letter, and \(1/l\) differs on the wildcard symbol by \(O(1/m)\)). This gives the \(S_v\) part of (24)--(25) by averaging with the Euclidean triangle inequality.

On \(V\)'s \(VV\) sockets the squared Hellinger cost of changing normalized \(W\) to \(g\) is \(O(e_{i,a})\) by (17) and bounded masses. On hard source rows the averaged marginals of \(M\), including wildcard targets, are \(O(1/m)\). To see the only nontrivial part, control the \(h\) terms on the unreplaced rows. If \(r^0_a<m^{-40}\) there are none since \(r_i(a)\le r^0_a\) for a hard pair. Otherwise, except at \(O(1)\) sockets we have \(r_i(a)\ge r^0_a/2\): conditional on the hard centre pair the expected total number of changed outputs is bounded by a constant, using the factorial tail of §2 at order \(100\) before dividing by \(r^0_a\). At the other sockets where the ratio is good use that the expected number of any specified letter in one word conditional on the centre pair is at most \(C d/m\). The unconditional tail beyond \(C d/(2m)\) is \(\le m^{-45}\) by the independent binomial bound before dividing by validity probability, for large enough \(C\); use the fixed single laws and divide by \(r^0_a\). These facts prove the assertion by summing the conditional frequencies and bounding the exceptional \(O(1)\) sockets by one each. On soft source rows the hard-target part is bounded by \(C W\) and, at each specified hard letter, only one further mixed target can contribute, at most \(P_*/m\) by the cap. This proves the hard-letter marginal bounds. Averaging the factorization into square-root sums and differences and applying Cauchy over sockets (also marginalizing before this step) yields the \(e_a^{\rm av}\) part of (24).

For soft rows at wildcard targets, before capping, the sum of absolute differences from \(W\) on those cells is at most \(C\sqrt{e_{i,a}/m}\) by Cauchy with their \(W\) mass \(O(1/m)\). A downward cap moves a value toward \(W\). The increased entries at the other end have total at most \(C e_{i,a}/P_*\) since activation implies \(x\ge cP_*^2\) and the increased entry is \(\le C h/P_*\). Normalizing contributes \(O(\sqrt{e_{i,a}}/m)\) when applied to the original \(W\) mass. On hard source rows the earlier averaged marginal bound already gives the required wildcard estimate. A special \(VU\) socket on \(V\) may have arbitrary marginals under \(h\), but its absolute difference from normalized \(W\) under the test is \(O(\sqrt{e_a^*})\) in total variation. This fits (24)--(25) and adds at most \(1/j_v\) to each hard marginal. Finally on \(U\), \(M/W=f_\lambda(x)\) is within \(\lambda\) of one and has square-root perturbation bounded by \(C\lambda|\sqrt h-\sqrt W|\), so ordinary \(O(1/m)\) marginal bounds and the improved estimates in (21) apply directly.

Fix \(\varepsilon=10^{-6}\). Say the row is regular when its \textbf{averaged} \(g\) has all compatible hard marginals at least \((1-\varepsilon)/m\) and hard--hard cells at most \(\varepsilon/(1000m)\). This then holds along the segment from \(P^0\) to \(g\). We record the precise exceptions used below. At a vertex write \[
 R_v(t,u)=\overline{r_{i'}(t,u)} .
\] Choose a fixed \(\theta>0\) much smaller than \(\varepsilon/1000\). Let \(N_v\) count its hard--hard cells exceeding \(\theta/m\). We may also count mixed cells exceeding \(\theta/m\) when \[
 \max_{\text{mixed }a}\mathbb E[\mathbf1_V r^0_a]\le \theta/(10m).
 \tag{26}
\] Take \(\eta<\theta/10\). Then \[
 \int_V N_v\preceq m^{.1}\mathcal D,\qquad
 \int_U N_v\lesssim A/L^2+o(\mathcal D/L).
 \tag{27}
\] For the bulk, drop the single possible boundary neighbour at cost \(O(1/(dm))\) per cell and the reference masses \(O(m^{-2})\). By (13) and duality into \(L^2(V)\), \[
 \int_V\left\|\sum_{w\sim v}\mathbf1_V(w)\delta^0(w)
             -d\,\mathbb E[\mathbf1_V\delta^0]\right\|^2
 \lesssim d\, A/(m L).
\] Divide by \(j_v^2\), use \(d/j_v=1+O(1/L)\), and apply the squared threshold bound \(C m^2\) times this fluctuation. The incidence errors contribute \(\lesssim (m^2/d)\int_V\sum_i\|\xi_i\|^2\) by Cauchy. This proves the first bound. For \(U\) the possible sources are distinct bulk vertices globally in the incidence integral. Each counted cell requires a positive constant fraction of the \(j_v\) neighbours to have that port cell at least \(\theta/(2m)\), since all cells are \(O(1/m)\). Its bulk centre cell is then at least \(\theta/(3m)\): for mixed entries the extra mass is at most \(O(1/m^2)\) from a change at the socket. Each such cell costs \(\Omega_\theta(L/m)\) in scalar centre divergence. Summing proves the second bound, in fact \(O_\theta(A/L^2)\) alone.

An unflagged boundary vertex has \textbf{all} rows regular, counting only hard--hard flags. Indeed on \(U\) the test is within \(1+O(\lambda)\) of normalized \(W\), whose hard marginals lose at most one opposite hard cell on restriction; its compatible joint entries are \((1+O(1/m))r_{i'}(t,u)\). On \(V\) the same reasoning with (17) shows a hard row at \(N_v=0\) is regular whenever \(e_a^{\rm av}\le c_*/m\) for sufficiently small fixed \(c_*\): for a single hard marginal or joint entry use the averaged \(O(1/m)\) hard-source bound above to get squared change \(\le C e_a^{\rm av}/m\) and ignore the one \(1/j_v\) error. More generally the number of compatible hard marginals below \(.9/m\) on a hard row is bounded by \[
 C m e_a^{\rm av} + C N_v(a),
 \tag{28}
\] where \(N_v(a)\) counts the flagged hard cells sharing the opposite fixed coordinate of \(a\) in either projection. This follows by the same summed squared change bound on hard source rows. In particular \(\sum_{a\ {\rm hard}} r^0_a N_v(a)\lesssim N_v/m\) by the one-letter margins.

For a soft row at \(V\), \(M\) at hard targets differs from \(W\) by at most the factor \(1\pm\kappa\), and the soft-target mass is \(O(m^{-1/2}+1/P_*)\) by the cap estimates. Hence for any fixed \(\gamma>0\), choosing \(\kappa\) and the \textbf{hard--hard} flag cutoff sufficiently small gives, in the absence of hard--hard flags, for compatible letters \[
 m\bar g_a^{(1)}(t)\ge1-\gamma-mR_v(t,*),\qquad
 m\bar g_a^{(2)}(u)\ge1-\gamma-mR_v(*,u),\qquad
 m\bar g_a(t,u)\le\gamma .
 \tag{29}
\] The special socket only changes either side by \(O(m/j_v)=o(1)\). Consequently if (26) holds, every soft row with no flags is regular. If (26) fails we still have \[
 A\ge c_\theta L/m
 \tag{30}
\] by the scalar divergence comparison for the mean as in §4, and can use (29) separately. In that case choose \(\gamma\) arbitrarily small compared to the fixed \textbf{mixed} threshold \(\theta\) and then reduce the hard--hard flag threshold independently, followed by \(\eta\). The estimates (27)--(28) allow separate fixed thresholds with constants depending on them. Even with flags, the number of soft-row hard marginals below \(.9/m\) is \(O(N_v+1)\), since total mixed-target mass in \(R_v\) is \(O(1/m)\), and the retained hard targets give the lower bound just used except for the excluded flagged cells. On \(U\) the same count for any row is \(O(N_v)\), with no mixed term needed since all targets use the small perturbation in (15).

This finishes the global estimates. The remaining step in (19) is to bound the averaged logarithm of (18), not the logarithm of a separately averaged word law.

\clearpage
\phantomsection\hypertarget{proof6}{}
\addcontentsline{toc}{section}{ER VI. Heterogeneous singleton expansions and the low-overlap inequality}
\markright{\small\sffamily\color{linkink}ER VI / Word expansions}
\kicker{PROOF SUPPLEMENT}
\section*{ER VI. Heterogeneous singleton expansions and the low-overlap inequality}\label{aux6-er-vi.-heterogeneous-singleton-expansions-and-the-low-overlap-inequality}

We complete \hyperlink{proof5}{ER V}, using its notation, inequalities and integral convention. The argument is conditional on the full unmarked tree throughout. The last section states exactly how the resulting information inequality combines with ER I--IV. We use \(O(\cdot)\) with constants allowed to depend on fixed gauges, and \(\preceq\) as in ER V for additional fixed powers of \(1+L\).

\subsection*{1. Word expansion, including a designated parent}\label{aux6-word-expansion-including-a-designated-parent}

Use the segment \(g_{i,a}(z)=P^0_{i,a}+z v_{i,a}\), \(0\le z\le1\), at internal sockets. Write \(G_p(z)\) for (18) of ER V at a fixed vertex, with \(p\) the conditioning state. Thus \(G_p(0)=1\). At each vertex separately, \[
 \sum_p \sigma_v^\circ(p)G_p'(0)=0:
 \tag{1}
\] on removing the conditioning, a differentiated socket contributes \(\sum_a\mu_i(a)\sum_b v_{i,a}(b)=0\). This uses the true planted port law, not an estimate of the frequency of singletons.

In the bulk \(V\), \(p=a\) is the centre pair. Before imposing the centre event, use independent internal inputs in each replica, conditioned to avoid the specified centre colour on a hard coordinate. Each hard coordinate must supply all other colours, and each soft one must miss at least two colours. These events have probabilities \(1-O(1/m)\) and \(\Theta(m^{-2})\), respectively, by ER I or direct factorial moments.

On \(U\), \(p=(x,y)\) is the pair of outputs to and inputs from the core. By ER IV §2 the internal inputs are conditioned on having centre \(x\) \textbf{before putting back \(y\)}. We distinguish three cases in each coordinate.

\noindent (i) If \(x\) is hard, the full centre is \(a=x\). The internal inputs must avoid \(a\) and supply all alternatives. A singleton in them switches an output to \(*\) only when its letter differs from \(y\).

\noindent (ii) If \(x=*\) and the full centre remains \(*\), the internal inputs must miss at least two colours outside the possible hard letter \(y\).

\noindent (iii) Otherwise \(x=*\), \(y\) is hard, and the full centre is a hard \(a\ne y\). The internal inputs miss exactly \(\{a,y\}\). Use the product law avoiding \(a\), impose the extra \textbf{specified absence} of \(y\), and require every other alternative. A position of this last kind will be called an activated coordinate.

The last possibility cannot be dropped. If a subset of \(j\) coordinates is activated, sum over their \(a\) values, or equivalently average over their \(m^j\) choices and multiply by \(m^j\). For fixed resulting \(a\) let \(s=s(a)\) count the soft coordinates still remaining. The outside multiplier in the conditional expectation, apart from the \(m^j\) choices, is bounded by \(C m^{2s}\). Indeed a soft coordinate of \(x\) contributes the inverse of a two-miss probability, but when activated also contributes the product of the probabilities of avoiding \(a\), of order \(m^{-2}\). In the bulk there is just \(j=0\) and the same bound applies. All implied constants are uniform. In what follows an activated contribution means its term with this multiplier and the factor \(m^j\) \textbf{included}, to be averaged over the indicated choices. For \(j=0\) use the same convention, whether in \(V\) or \(U\).

At a position where the input pair \(b\) is allowed by the full centre \(a\), let \(I\) be the hard coordinates on which its letter is a switching singleton, including the possible parent in checking uniqueness. Write \(a^I\) for replacing the indicated entries by \(*\). After cancelling the reference product law, the position weight is \[
 \frac{l_{i,a^I}}{l_{i,a}}\, g_{i,a^I}(z)(b).
 \tag{2}
\] This is because \((l_{i,a^I}/l_{i,a})P^0_{i,a^I}(b)=P^0_{i,a}(b)\) on this support. Expand (2) by Boolean inversion. The unpinned weight is \(g_{i,a}(z)\); a nonempty subset \(J\) of hard coordinates forced to be switching singletons has additional weight \[
 z\,D_{i,J}(b),\qquad
 D_{i,J}(b)=\sum_{I\subseteq J}(-1)^{|J|-|I|}
                          (l_{i,a^I}/l_{i,a})v_{i,a^I}(b).
 \tag{3}
\] For each hard coordinate expand its remaining all-hit condition by inclusion-exclusion; for a soft one use \(\mathbf1_{\{M\ge2\}}=\sum_{\ell\ge2}(-1)^\ell(\ell-1)\binom M\ell\) where \(M\) counts the allowed missing colours. Thus in each coordinate an excluded set consists of any specified extra absence, the chosen absences and the chosen singleton colours. A singleton colour has exactly one pin and is forbidden elsewhere. A pin can be shared across coordinates. At an unpinned position put \[
 U_i(z)=\Pr_{g_{i,a}(z)}(b_1\notin S_1,\ b_2\notin S_2).
\] For \(r=|S_1|+|S_2|\) and \(h\) distinct pins, \(r\ge2s+j+h\). A term for fixed sets, singleton designations, sharing and placement uses \[
 z^h\prod_{\rm pins}D_{\rm pin}\ \prod_{i\ {\rm unpinned}} U_i(z)
 \tag{4}
\] with the above outside multiplier and inclusion coefficients. In \(D_{\rm pin}\) take the indicated cell of (3), or sum over the permissible other coordinate. This formula treats a pin in just one selected coordinate by \textbf{not} forcing any further singleton restrictions on the other coordinate. The selected letters in each coordinate are distinct.

\subsection*{2. Regular rows: estimates with the losses shown}\label{aux6-regular-rows-estimates-with-the-losses-shown}

Recall the row sizes \(b_a\) of ER V (21); define \[
 b_{a,1}=\sum_{|I|=1} b_{a^I},\qquad
 b_{a,2}=b_{(*,*)}\mathbf1_{\{a\ {\rm hard}\}},\qquad
 B_a=b_a+b_{a,1}+m^{-1/2}b_{a,2},
\] with replacements only on hard coordinates. Set \(\xi=1/10\). For a regular averaged row as in ER V §7, the absolute error after subtracting the value and first derivative at zero of its contribution, evaluated at one, is at most \[
 C m^\xi\left[
   (\mathbf1_{\{s>0\}}+m^{-1}) b_a^2+
   m^{-1} b_a B_a +m^{-2}B_a^2
 \right]\quad(j=0),
 \tag{5}
\] and for each activated contribution at most \[
 C m^\xi\left[
   m^{1-j}b_a^2 +m^{-j-1/2}b_a B_a+m^{-j-2}B_a^2
 \right]\quad(j\ge1).
 \tag{6}
\] Its activated first derivative is bounded by \[
 C m^\xi\left[m^{1/2-j}b_a+m^{-1-j}B_a\right].
 \tag{7}
\] Only the averaged row for \(a\) itself must be regular, not any of the masked rows.

Here are details. We always have, also with up to two more positions differentiated and removed, \[
 \prod_{i\ {\rm retained}}U_i(z)
    \le e^{h+2}\exp\left[-\sum_i(1-U_i(z))\right].
 \tag{8}
\] For \(1\le r\le128\), the lower bound on hard marginals and upper bound on hard joint cells in ER V give the right side at most \(C m^{-2r+4\varepsilon r}\), \(\varepsilon=10^{-6}\). Indeed the average excluded mass is at least \([(1-\varepsilon)r-\varepsilon |S_1||S_2|/1000]/m\) and \(j_v=2mL+O(m)\). The count of letters is at most \(C m^{r-j}\) before the \(m^j\) factor for activations. Equivalently, average over the freely chosen distinct letters uniformly within each coordinate, independently across coordinates. The \(j\) specified absences are fixed, never used as pin letters.

In a bound on the absolute sum over placements we may allow repeated socket choices once (8) has been used; each marked factor then costs \(j_v\) times its \textbf{average absolute value} over positions. By ER V (24)--(25), the following scaled averages have the indicated root-mean-square bounds over the free letter choices (fixed powers of \(L\) suppressed): \[
 \begin{array}{c|c}
 m\,\overline{|U_i'|}& C b_a\text{ if }j=0,\quad
                         C\sqrt m\, b_a\text{ if }j>0\\
 m\,\overline{|D_{\rm pin}|}\text{ on a single pin}
                         & C(b_a+b_{a,1})\\
 m\,\overline{|D_{\rm pin}|}\text{ on a shared pin}
                         & C m^{-1/2}(b_a+b_{a,1}+b_{a,2}).
 \end{array} \tag{9}
\] To check this, \(U_i'\) is a signed sum of a bounded number of hard marginal entries and hard--hard cells, since the total signed mass vanishes. A fixed index loses at most \(\sqrt m\) compared with the marginal RMS scale. A single pin uses a free marginal minus finitely many cells; even a cell with the other index fixed has the required one-free-index bound. At a shared pin both indices are free and the second squared average gains \(1/m\). Ratios of the \(l\)'s are bounded. Any other scaled pin factor is bounded by a fixed power of \(L\) using the hard-letter caps of ER V §7. These statements concern separate averages; Cauchy, not independence between pins, bounds the product of two selected factors.

For \(h=0\) take two derivatives of the unpinned product. The zero-exclusion term, if present, is constant. For \(h=1\), subtract the linear term by differentiating the unpinned product once and retaining the pin. For \(h\ge2\), the constant and linear terms are zero, so simply keep two pin factors for (9) and bound the rest by the caps. Every scaled \(1/m\) absorbs its placement factor up to \(O(L)\). The total remaining multiplier is at most a fixed power of \(L\) times \(m^{2s-r+4\varepsilon r}\). Taking \(r\ge2s+j+h\) proves (5)--(6) in this range; \(h=0,1\) with one marked factor gives (7). This treatment avoids any assumption that the socket rows coincide.

For \(r>128\) use the Poisson interpretation of (8): its exponential factor is the probability of avoiding both sets in a Poisson number of independent draws of mean \(j_v\) from the \textbf{averaged} row at \(z\). For each choice of sets, summing singleton designations and placement and sharing costs at most \((C(1+L)^{12})^r\), apart from the outside and selected derivative factors. Indeed process the first-coordinate singleton letters in order, either taking a single pin or summing a shared pin over available second letters. Its summed absolute weight including placements is bounded by \(C j_v L^{10}/m\) by the averaged hard marginal cap; remaining second letters are handled the same way. Discard the no-repetition restriction for an upper bound. The inclusion coefficients and \(e^{h+2}\) fit by increasing \(C\). For two marked factors (or one in (7)) use the absolute mass bound after ER V (25) with the \(j_v\) placement factor, even when summing over partners. The choices of marked slots in the grouping cost at most \((2m+4)^2\). Including \(m^{2s+j}\) this fits an extra factor \[
 m^{16}(b_a+b_{a,1}+b_{a,2})^\ell
\] for \(\ell=1,2\) marked factors, for large \(m\). In each coordinate the probability of at least \(u\) missed allowed colours in the Poisson test is at most \(\binom ku(C m^{-2+2\varepsilon})^u\le(C m^{-1+2\varepsilon})^u\). Thus if \(M_1,M_2\) count the misses and \(P=C(1+L)^{12}\), the sum of the remaining bounds is at most \[
 \mathbb E\left[(1+P)^{M_1+M_2}\mathbf1_{\{\max M_i>64\}}\right]
 \le O(m^{-31})
\] by Cauchy and the one-coordinate tails (the second moments are bounded, and restricted to more than 64 misses are \(O(m^{-62})\)). This more than covers the allowed powers of \(m\) in (5)--(7), proving them in full.

\subsection*{3. The unactivated derivative and summation on regular rows}\label{aux6-the-unactivated-derivative-and-summation-on-regular-rows}

There is a better bound for the first derivative of the \(j=0\) contribution, with \textbf{no regularity condition}: \[
 C(1+L)^6\left[
       b_a/\sqrt m+b_{a,1}/m+b_{a,2}/m^3+
       \mathbf1_{\{v\in V,\ s>0\}}
       (e_a^{\rm av}/P_*+\sqrt{e_a^*}/j_v)
                 \right].
 \tag{10}
\] We include the direct verification to account for a possible parent. Differentiate the original position formula (2) in one socket at zero. If no output there switches, in a hard coordinate the coefficient is independent of the current permitted input: the other internal inputs have to supply all alternatives. The one exception on \(U\) is a hard input equal to the parent letter, when the other inputs may also miss just this letter; the extra coefficient is \(O(m^{-2})\). In a soft coordinate, the coefficient distinguishes only a wildcard, the possible parent letter, and other hard letters. The normalized difference from a constant is \(O(1/m)\): to matter, the other inputs must miss just two allowed letters including the specified one, whose probability in the unnormalized two-miss test is \(O(m^{-3})\). All normalized coefficients are bounded. The two factors multiply by independence. Subtract the constant part using \(\sum_b v_{i,a}(b)=0\). The remaining terms are signed marginal or cell values at these finitely many exceptions, each bounded in averaged absolute value by (24)--(25) of ER V. Summing \(j_v\) positions gives the first and last terms of (10).

On a switched hard coordinate its letter is a colour other than the centre or hard parent letter, and all other internal positions miss just that alternative among the required ones. The normalized coefficient is \(O(m^{-2})\), independent of the prescribed letter within this class. A switched derivative therefore sums \(v_{i,a^I}\) over rectangles specified by singletons or complements of finitely many symbols. By (24)--(25) and total signed mass zero these averages cost at most \(C(1+L)^5 b_{a^I}\) (use \(e_a^{\rm av}\le b_a^2\) on \(V\) and bounded \(b_a\)). This gives the two remaining terms. In particular the bound (10) is uniformly \(o(1)\), and \(O((1+L)^6/m)\) on hard rows of the bulk, since only the switching terms are then present.

For integrating these estimates, the following preimage observation is useful. For either actual or reference centre weights on \(V\) the total weight of all labels giving a fixed masked label by one replacement is at most \(C/m\) by the single marginals, and by two replacements is at most one. Compare with \(\mu^0_a\asymp m^{-2}\) and use ER V (22). Thus \[
 \int_V\sum_a(\sigma_v+\sigma_v^\circ)(a)B_a^2
     \preceq m^{1.1}\mathcal D .
 \tag{11}
\] The factor \(m^{-1/2}\) for coincident pins in \(B_a\) is needed here. In \(U\) the same statements apply to the distribution of \(x\) in \(p=(x,y)\); for each activated contribution they also apply to \(a\) after the indicated uniform average over activated letters. For at least one activation the weight on each resulting \(a\) is at most \(C/m^2\) even before using any regularity: one coordinate is averaged uniformly over \(m\) choices, and if the other is not activated its one-letter marginal is \(O(1/m)\). Hence, under either set of weights and with or without activations, ER V (23) gives \[
 \int_U \sum_p \sigma_v(p)\operatorname{avg}_{a|p} b_a^2
      \preceq m^{-.3}\mathcal D,\qquad
 \int_U \sum_p \sigma_v(p)\operatorname{avg}_{a|p} B_a^2
      \preceq m^{.7}\mathcal D ,
 \tag{12}
\] and likewise for \(\sigma_v^\circ\). The notation \(\operatorname{avg}_{a|p}\) here stands for any one of the at most four choices of activated subset with its averaging; inadmissible choices contribute zero.

By (10)--(11) and ER V (22), \[
 \int_V \sum_a(\sigma_v+\sigma_v^\circ)(a)|G_a'(0)|^2=o(\mathcal D).
\] Indeed the \(b_a,B_a\) terms cost \(\preceq m^{-.9}\mathcal D\), the \(e_a^*\) term \(\preceq m^{-1.3}\mathcal D\), and the squared \(e_a^{\rm av}/P_*\) term at most \(C(1+L)^{12}(A+E/d)/L^{20}\) since the \(e\)'s are bounded. By (1), subtract the reference weights from the actual weights in the integrated first derivative; Cauchy with the Hellinger bound for \(A\) shows it costs \(o(\mathcal D)\).

On \(U\) use unflagged vertices only (no hard--hard flags); every row there is regular. By (7), (10) and (12), \[
 \int_{U,\ {\rm unflagged}}\sum_p
     (\sigma_v+\sigma_v^\circ)(p)|G_p'(0)|^2
        \preceq m^{-1.3}\mathcal D .
 \tag{13}
\] In (7) the indicated \(m^\xi\) may here be replaced by a fixed power of \(1+L\): the derivative is taken \textbf{at zero}, so in (8) the one-step hard marginals are \(1/m+O(m^{-2})\) on compatible letters, and joint masses \(O(m^{-2})\); the exponent loss \(4\varepsilon r\) is not incurred. In fact the bounded-order calculation now has no powers of \(m\) beyond those explicitly listed in (9) and the leading exponents in (7). Thus (12) gives \(m^{-1}m^{-.3}\) or \(m^{-2}m^{.7}\), as stated. Subtract the reference weights at every unflagged vertex using (1). The Hellinger cost of the conditioning is \(B\le m^{1.1}\mathcal D\), so (13) gives an integrated \(o(\mathcal D)\) again. Flagged boundary vertices will be estimated directly without a derivative subtraction.

For the nonlinear error in (5) on regular bulk rows, the leading term in brackets costs \(\preceq(m^{-.3}+m^{-.9})\mathcal D\) by the soft and total estimates of ER V (22). The next term costs \(\preceq m^{-1}m^{(.1+1.1)/2}\mathcal D\) by Cauchy, and the last \(\preceq m^{-2}m^{1.1}\mathcal D\). Even after multiplication by \(m^\xi\) this is \(o(\mathcal D)\). For unflagged \(U\) apply (12) to (5) and (6); the leading term is at most \(\preceq m^{-.3}\mathcal D\) before \(m^\xi\), and the other terms smaller by Cauchy. Hence the same conclusion holds. We have used \(\log G(1)\le G(1)-1\) on these rows, summing all activated and unactivated contributions before subtracting the constant and first derivative. In particular an activated term is not being logged or normalized in isolation.

\subsection*{4. The irregular rows}\label{aux6-the-irregular-rows}

For these bounds use the actual singleton placements in (2) at \(z=1\), all terms nonnegative. After specifying the switching singletons, unpinned positions must still avoid these colours in the corresponding coordinate. Dropping the requirement that other singletons not occur is an upper bound. Thus the same summation over placements and shared pins as in §2 costs at most \(P^r\) for \(r\) designated letters, with \(P=C(1+L)^{12}\) enlarged for (8), now using nonnegative rows in (2). In a soft coordinate we may either drop the additional absence requirement for a crude bound or select a missing pair by a union bound when specified below. Hard all-hit requirements may be dropped. For \(U\) the possible multipliers for the four cases cost at most \(C m^4\) altogether, and in this crude estimate any additional specified absence can also be dropped.

Call a compatible hard marginal of the averaged \(g\) deficient if below \(.9/m\), and denote their total number by \(b_{\rm def}\). By (8) and the Poisson interpretation, the sum over singleton sets, including the empty one, is bounded by \[
 \mathbb E(1+P)^{M_1+M_2}
       \le (1+P)^{b_{\rm def}}\big(1+O((1+L)^{24}m^{-.8})\big),
 \tag{14}
\] where \(M_i\) are counts of missing permitted letters in the Poisson experiment. Indeed each nondeficient letter has no occurrence with probability \(\le C m^{-1.8}\); inside a coordinate the Poisson counts are independent and between coordinates use Cauchy. In the hard, unactivated bulk case the outside multiplier is \(1+O(1/m)\) and the empty-set term in the sum is bounded by one before that multiplier. No absolute constant loss is needed there.

\textbf{Flagged \(U\).} Use only hard--hard flags on \(U\). If \(N_v\ge1\), (14) and ER V §7 give, uniformly in the parent, \[
 \log G_p(1)\le C L+C N_v\log(2+L).
\] The integral over these vertices is \(o(\mathcal D)\) by ER V (27). This completes the boundary estimate.

\textbf{Irregular hard rows in the bulk.} Use the flag count of ER V, adding mixed flags only if its (26) holds. Treat all hard rows of a flagged vertex by (14). At unflagged vertices treat only the rows not certified regular by the average error test in ER V §7. When applying that test and (28) there, use \(\tilde e_a=\overline{\mathbf1_{VV}\mathbf1_{\{r_i(a)\ge m^{-40}\}}e_{i,a}}\): a replaced row has zero perturbation relative to \(W\), so this smaller error suffices in their proofs. We use the improvement \[
 \int_V\sum_{a\ {\rm hard}} r^0_a\tilde e_a
       \lesssim (E+A)/d .
 \tag{15}
\] For \(r^0_a\gtrsim m^{-2}\) the incidence masses are at least half the centre mass for large \(m\), since the loss is at most \(C/m^3\). For smaller \(r^0_a\) where this comparison is not automatic, the individual centre cell costs \(\Omega(m^{-2})\) in \(D_0\) (use a sufficiently small fixed cutoff). Below \(m^{-40}\) every hard source row is replaced. Otherwise, as in ER V §7, only a bounded number of sockets have \(r_i(a)<r^0_a/2\) by the conditional singleton tail. On these use the bounded error and charge \(C r^0_a/j_v\) to the cell divergence divided by \(d\). This proves (15).

By (14) and (28) of ER V, the logarithm on each such hard row is at most \[
 C(1+L)^{24}m^{-.8}
    + C\log(2+L)\big(m\tilde e_a+N_v(a)\big).
 \tag{16}
\] Subtracting (10) only adds \(O((1+L)^6/m)\). The total weighted mass of these rows is bounded by \(\int_V N_v+C m(E+A)/d\), using \(\tilde e_a>c_*/m\) at the unflagged exceptions. Also \(\sum r^0_a N_v(a)\lesssim N_v/m\). Thus by (15) and ER V (27) the integrated cost of (16) relative to the derivative is \(o(\mathcal D)\): the average error term has factor \(O(\log(2+L)/L)\) and the flags have at most \(m^{.1}\) times a polylogarithm against \(\mathcal D\) before the negative powers.

\textbf{Soft rows in the bulk.} At flagged vertices of \(V\), (14) gives \(\log G_a(1)\le C L+C(N_v+1)\log(2+L)\). The total weight on soft rows is \(O(1/m)\) at each vertex, and (10) is bounded, so ER V (27) makes the integrated cost \(o(\mathcal D)\). At unflagged vertices there is nothing left if ER V (26) holds. Otherwise we have \(A\ge c_\theta L/m\) and treat all unflagged soft rows as follows.

Use the sharper (29) of ER V for arbitrarily small fixed \(\gamma\). On an unflagged soft row, designate exactly two missing colours in each soft coordinate by a union bound and any switching singletons in a hard coordinate if present. If \(r\) letters in all are designated, the two set sizes have product at most \(2r\). By (29) the sum of excluded masses over all internal positions is at least \[
 j_v\left[
 \frac{(1-3\gamma)r}m-
          \sum_{t\in S_1}R_v(t,*)-\sum_{u\in S_2}R_v(*,u)
          \right].
\] Applying (8), using \(j_v=2mL+O(m)\), gives the upper bound \[
 (C m^{-2+6\gamma})^r
 \prod_{t\in S_1}m^{2mR_v(t,*)}
 \prod_{u\in S_2}m^{2mR_v(*,u)}
 \tag{17}
\] for avoidance (absorbing fixed factors per designated letter). At every bulk vertex except a fraction \(o_m(1)\), \[
 m\sum_t R_v(t,*)\le\tfrac12+\gamma,\qquad
 m\sum_u R_v(*,u)\le\tfrac12+\gamma .
 \tag{18}
\] Indeed both sums before multiplication by \(m\) are bounded by the average of \(u_{w\to v}/q_i\) over all neighbours, regardless of the joining. At the unconditioned Poisson root the incoming fields at fixed degree are independent with mean \((1+O(L/m))/(2m)\) and second moment \(O(m^{-2})\) by ER I. Apply Chebyshev in the good degree band before restricting to the bulk. Exceptional vertices cost \(o_m(L/m)=o(\mathcal D)\) by the crude soft bound, since in this case the global price has the stated positive lower bound.

By convexity and (18), the sums over letters of the factors \(m^{2mR_v(t,*)}\) and their transposes are at most \(C m^{1+2\gamma}\) (concentrating the available mass in one entry maximizes the sum). Thus (17) summed over the designated sets, including the polylogarithmic placement cost, has optional ratio \(C(1+L)^{12}m^{-1+8\gamma}=o(1)\) for additional singleton letters. The \(2s\) mandatory absences give at most \([C(1+L)^{12}m^{-1+8\gamma}]^{2s}\). After the outside \(O(m^{2s})\) factor, \[
 \log G_a(1)\le32\gamma L+O(\log(2+L)).
 \tag{19}
\] The soft mass is \(O(1/m)\); the derivative (10) is uniformly bounded. Choose \(\gamma\) sufficiently small relative to the fixed mixed flag threshold \(\theta\) so the total cost is at most \(A/8+o(\mathcal D)\). This use of a small \emph{additive} error in (18) is confined to the branch with \(A\ge c_\theta L/m\).

\subsection*{5. Conclusion}\label{aux6-conclusion}

Choose the fixed mixed flag threshold small enough for the regularity criterion of ER V, then \(\gamma\) for (19), then \(\kappa\) and the hard--hard flag threshold small enough for (29) of ER V and regularity. Finally take the fixed cutoff \(\eta\) sufficiently small, also making the \(C\eta\) of (19) in ER V less than \(1/8\), and choose \(c_*\) for the hard rows. All choices are fixed before letting \(m\) be sufficiently large. Combining §§2--4 gives \[
 \int_{V\cup U}\sum_p\sigma_v(p)\log G_{v,p}
       \le A/8+o(\mathcal D).
\] Therefore (19) in ER V implies \[
 0\le\mathcal F\le -\tfrac34 A-\tau B-c_\kappa E-c\lambda F+o(\mathcal D).
\] This forces \(\mathcal D=0\). By (5) of ER V also \(K=0\); equivalently one may return to the upper bound on the full \(\mathcal F\) before replacing its left side by zero in (19). We conclude \(\mathcal F\le0\), proving \textbf{ER II (8)}. No strictness is required. \(\square\)

For each sufficiently large \textbf{fixed} \(k\), \hyperlink{proof1}{ER I} gives a unique crossing \(d_k^*\) of the small-mean fixed-point rate in the interval \(d=(2k-1)\log k-c\), \(0\le c\le2\), and identifies this with the published ACG upper criterion. In the positive part of this interval \hyperlink{proof2}{ER II}, \hyperlink{proof3}{ER III} and the estimate just proved yield colourability whp at every strictly smaller density. Take a density strictly between a desired \(d<d_k^*\) and the crossing, still in the positive interval. For \(d>d_k^*\) use \href{https://arxiv.org/pdf/1812.09691}{ACG Theorem 1.3}. Thus we obtain \[
 \boxed{\displaystyle
 \lim_{n\to\infty}\Pr\big(G(n,d/n)\text{ has a proper }k\text{-colouring}\big)
   =\begin{cases}1&d<d_k^*,\\0&d>d_k^*.\end{cases}}
\] This does not assert the value at equality, any explicit lower cutoff on \(k\), or simultaneous growth of \(k\) with \(n\).

\clearpage
\phantomsection\hypertarget{proof7}{}
\addcontentsline{toc}{section}{Alternating reveals across one edge}
\markright{\small\sffamily\color{linkink}Alternating reveals}
\kicker{PROOF SUPPLEMENT}
\section*{Alternating reveals across one edge}\label{aux7-alternating-reveals-across-one-edge}

We give a direct proof of \hyperlink{proof5}{ER V (13)}. It works for ordered trees, with no invariance assumption on a field under reordering. The same argument applies to every offspring law coming from a degree distribution by size bias.

Let the root degree \(D\) have mean \(d>0\) and finite variance \(v\). Conditional on the degree, give the root independent branches. At each newly reached vertex draw the size-biased degree, put the back socket uniformly in its row and generate the remaining branches independently by the same rule. A depth-one half-tree records the degree and the back position. Depth zero records nothing.

Use two inner products. At a root take the ordinary expectation. At an oriented edge take \textbf{\(d\) times} the expectation under two independent such half-trees \(A,B\). This is exactly the expectation of the sum over all root sockets. Indeed each degree-\(j\) vertex appears with probability \(j\Pr(D=j)/d\) and the selected position is uniform among its \(j\) sockets. In the edge space, \(F\) reads a root field \(f\) at the \(A\) end and \(G\) reads \(g\) at the \(B\) end. Put \(\bar f=\mathbb E[D f]/d\) and likewise for \(g\).

For square-integrable vector fields supported on degrees at most \(K\), we claim \[
 \left|\langle F,G\rangle_e-d\langle\bar f,\bar g\rangle\right|
 \le 2\sqrt K\,\|f\|_r\|g\|_r.                                      \tag{1}
\]

\subsection*{Which reveal can have a large effect?}\label{aux7-which-reveal-can-have-a-large-effect}

First take finite-radius fields. Write \(A_t,B_t\) for the depth-\(t\) information. Starting with no information, alternate \[
 (A_{t-1},B_{t-1})\longrightarrow (A_t,B_{t-1})
 \longrightarrow (A_t,B_t).
\] Let \(p\) be the sum of the changes of the conditional expectation of \(F\) at the \textbf{second} arrows and \(q\) the corresponding sum for \(G\) at the \textbf{first} arrows. These are orthogonal projections on two mutually orthogonal groups of martingale differences. After sufficiently many rounds the fields are known. In particular, writing \(X=F-\bar f,\ Y=G-\bar g\), \[
 X-p\perp Y-q,\quad X-p\perp p,\qquad
 \langle X,Y\rangle_e=\langle p,Y\rangle_e+\langle X-p,q\rangle_e .
\]

The key inequalities are \[
 \|p\|_e\le\|f\|_r,\qquad \|q\|_e\le\|g\|_r.                         \tag{2}
\] To prove the first, return to a root with degree \(j\) and branches \(B^1,\ldots,B^j\). Evaluate \(p\) at each socket \(i\) with \(B=B^i\). At round \(t\) its increment depends on the degree, the socket index, all branches through depth \(t-1\), and the extension of \textbf{only} branch \(i\) to depth \(t\). Given the degree and those depth-\((t-1)\) histories, it has mean zero. Different sockets therefore have orthogonal increments in the same round, by conditional independence. Different rounds are orthogonal by conditioning just before the later layer. This argument uses the back position to recover the order of the other branches.

For \(q\) at the other root the first arrow knows only the other branches through depth \(t-2\) for \(t\ge2\). Its conditional mean stays zero after extending those branches to depth \(t-1\), by independence. At \(t=1\) it sees only the new branch, independent of the root degree and other branches. This gives exactly the same orthogonality.

Consequently the sum \(Sp\) over all sockets satisfies \[
 \|Sp\|_r^2=\|p\|_e^2,\qquad
 \langle f,Sp\rangle_r=\langle F,p\rangle_e=\|p\|_e^2 .
\] Cauchy proves (2), also at zero norm. This is where the sum over potentially many sockets costs \textbf{no degree factor}. Now \(\|X\|_e^2\le\mathbb E[D\|f\|^2]\le K\|f\|_r^2\) and similarly for \(Y\). Applying Cauchy to the two cross terms gives (1). For general fields, condition on increasing finite root neighbourhoods including the degree. The bounded degree support persists, so root \(L^2\) convergence implies edge \(L^2\) convergence and (1) passes to the limit.

\subsection*{Removing the degree bias}\label{aux7-removing-the-degree-bias}

We have \(\|\bar f-\mathbb E f\|\le\sqrt v\,\|f\|_r/d\) by subtracting \(d\) from \(D\). Thus replacing the means in (1) by the ordinary root means adds at most \[
 (2\sqrt v+v/d)\|f\|_r\|g\|_r .
\] For Poisson degrees and \(K=2d\), this proves (13) with constant \(2\sqrt2+3\) when \(d\ge1\). For constant degree there is no correction. The fields may include conditional distributions given the entire unmarked tree. The argument concerns independent branches of that tree and requires no conditional independence between two warning assignments.

\subsubsection*{Lean scope}\label{aux7-lean-scope}

\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/EdgeOrth.lean}{EdgeOrth} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/Alternate.lean}{Alternate} prove the inner product argument in (1)--(2) from the socket identities, orthogonality of the increments and degree bounds. The statement allows the socket sum to be restricted to degrees at most \(K\). Its squared norm can only decrease and the pairing with the original field is unchanged. This yields a finite slot set even with unbounded degrees.

\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/ER/OneLayer.lean}{OneLayer} proves the cross-slot orthogonality for a finite independent array of seeds. A new seed may encode all the choices in a branch at the current depth. The conditional expectation before revealing it is a finite average over hidden coordinates. The increment may use any subset of earlier layers but must hide the other current seeds and all later ones. Constructing the alternating conditional expectations on the random tree and verifying the hypotheses there remain separate formalization work.

\clearpage
\phantomsection\hypertarget{proof8}{}
\addcontentsline{toc}{section}{Appendix A. Entropy under Poisson degree bias}
\markright{\small\sffamily\color{linkink}Appendix A / Poisson bias}
\kicker{PROOF SUPPLEMENT}
\section*{Appendix A. Entropy under Poisson degree bias}\label{aux8-appendix-a.-entropy-under-poisson-degree-bias}

We record the comparison used in \hyperlink{proof3}{ER III}. Write \(m=k-1\), \(L=\log m\), \(d=(2k-1)\log k+O(1)\) and \(f_j=e^{-d}d^j/j!\). The \(x^j\) are probability vectors of length \(k\) conditional on vertex degree \(j\). The corresponding distribution at a uniformly chosen edge end uses weights \(jf_j/d\). Here \(U_k\) is uniform and \(D\) denotes relative entropy with natural logarithms. The labels in this appendix refer to the Poisson estimates used in ER III.

We allow a bounded vector \(\sigma\) vanishing on a maximum coordinate. The comparison used in ER III takes \(\sigma=0\).

\subsection*{The variable-degree price}\label{aux8-the-variable-degree-price}

This is the step where simply substituting the mean degree in a regular-graph argument would fail. Fix one row or column of the overlap matrix. Thus \(x=\sum_j f_j(j/d)x^j\). We claim \[
 \sum_j f_j[-D(x^j\|U_k)+x^j\cdot\sigma]
 \le -D(x\|U_k)+x\cdot\sigma+\mathcal R(x,\sigma;h), \tag{A.1}
\] where for any scalar \(h\) one may take \[
 \mathcal R(x,\sigma;h)
 =\sum_i x_i\left[\exp\{d(e^{w_i/d}-1-w_i/d)\}-1\right],
 \qquad w_i=\log x_i-\sigma_i-h. \tag{A.2}
\] For positive coordinates test the entropy by \(\sigma_i+(j/d)(\log x_i-\sigma_i)\). After summing over \(j\), the linear term has the \textbf{socket} law \(x\), leaving the error \(\sum_j f_j\log\sum_i x_i\exp[(j/d-1)w_i]\) since \(\mathbb E J=d\). Use \(\log v\le v-1\) and the Poisson generating function. For \(x_i=0\), positive \(j\) put no mass there; at \(j=0\) the test is simply \(\sigma_i\). In (A.2) take the continuous summand limit \(e^{\sigma_i+h-d}\), exactly accounting for degree zero.

Here are the bounds needed, uniform in the line: \[
 \begin{array}{ll}
 \max x_i\le1/3,\ \sigma=0,\ h=-\log k:
 &\mathcal R\le O(1/k)\,D(x\|U_k),\\
 \max x_i=1-u\ge1/3,\ \sigma\text{ as above},\ h=0:
 &\mathcal R\le O(uL/m)+O(L/m^2).
 \end{array} \tag{A.3}
\] For detail, set \(g_d(z)=\exp(d(z^{1/d}-1))-z\) for \(z\ge0\), so each summand is \(e^{h+\sigma_i}g_d(x_i e^{-h-\sigma_i})\). For \(z=e^{-v}\), \(0\le v\le d\), the inequality \(0\le d(e^{-v/d}-1)+v\le v^2/(2d)\) gives \(g_d(z)\le e^{-v/2}v^2/(2d)\), and for \(v>d\) it is bounded by \(e^{-d/2}\). Hence for \(0\le z\le1\), \(g_d(z)\le O(1/d)(z\log z-z+1)\), using the quadratic zero of the bracket at one. For \(1\le z\le k\), Taylor's theorem gives \(g_d(z)\le O(1/d)z\log^2 z\le O(\log k/d)(z\log z-z+1)\). This proves the first bound in (A.3).

For the second, put \(h=0\). The maximum coordinate has \(\sigma_i=0\) and contributes \(O(u^2/d)\) since \(u\le2/3\). Elsewhere, if \(x_i\ge m^{-4}\) then \(|w_i|=O(L)\) and each summand is at most \(O(x_i L^2/d)\). If \(x_i<m^{-4}\) it is \(O(m^{-4})\) by monotonicity of the exponential term in \(g_d\) and bounded \(\sigma_i\). Summing proves the second bound. In particular at a near-copy overlap with \(u=O(1/m)\) the cost is \textbf{not} of order \(L/m\): it is only \(O(L/m^2)\). Taking a single common centring across different lines would obscure this.


\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{99}
\bibitem{ERAF} D.~Achlioptas and E.~Friedgut.
\href{https://cgi.di.uoa.gr/~optas/papers/k-col-threshold.pdf}{A sharp threshold for \(k\)-colorability}.
\emph{Random Structures Algorithms} \textbf{14} (1999), 63--70.

\bibitem{ERAL} P.~M.~Aronow and P.~Lopatto.
\href{https://hexagonmath.org/2610.00608v1}{Existence of the \(q\)-colorability threshold for sparse random graphs}.
Hexagon 2610.00608v1 (2026).

\bibitem{ERCar} G.~Carenini.
\href{https://eccc.weizmann.ac.il/report/2026/329/}{A proof of the Achlioptas--Friedgut convergence conjecture}.
ECCC TR26-329 (2026), \href{https://arxiv.org/abs/2611.21665}{arXiv:2611.21665}.

\bibitem{ERAN} D.~Achlioptas and A.~Naor.
\href{https://doi.org/10.4007/annals.2005.162.1335}{The two possible values of the chromatic number of a random graph}.
\emph{Ann. of Math.} \textbf{162} (2005), 1335--1351.

\bibitem{ERCV} A.~Coja-Oghlan and D.~Vilenchik.
\href{https://doi.org/10.1093/imrn/rnv333}{The chromatic number of random graphs for most average degrees}.
\emph{Int. Math. Res. Not.} \textbf{2016} (2016), 5801--5859.

\bibitem{ERCO} A.~Coja-Oghlan.
\href{https://doi.org/10.37236/3337}{Upper-bounding the \(k\)-colorability threshold by counting covers}.
\emph{Electron. J. Combin.} \textbf{20} (2013), no.~3, P32.

\bibitem{ERMPWZ} R.~Mulet, A.~Pagnani, M.~Weigt and R.~Zecchina.
\href{https://arxiv.org/abs/cond-mat/0208460}{Coloring random graphs}.
\emph{Phys. Rev. Lett.} \textbf{89} (2002), 268701.

\bibitem{ERKPW} F.~Krzakala, A.~Pagnani and M.~Weigt.
\href{https://arxiv.org/abs/cond-mat/0403725}{Threshold values, stability analysis and high-\(q\) asymptotics for the coloring problem on random graphs}.
\emph{Phys. Rev. E} \textbf{70} (2004), 046705.

\bibitem{ERZK} L.~Zdeborov\'a and F.~Krzakala.
\href{https://arxiv.org/abs/0704.1269}{Phase transitions in the coloring of random graphs}.
\emph{Phys. Rev. E} \textbf{76} (2007), 031131.

\bibitem{ERACG} P.~Ayre, A.~Coja-Oghlan and C.~Greenhill.
\href{https://arxiv.org/abs/1812.09691}{Lower bounds on the chromatic number of random graphs}.
\emph{Combinatorica} \textbf{42} (2022), 617--658.

\bibitem{ERPotts} D.~Panchenko.
\href{https://arxiv.org/abs/2611.20345}{The M\'ezard--Parisi formula for diluted Potts models}.
arXiv:2611.20345 (2026).

\bibitem{ERLiu} M.~Liu.
\href{https://hexagonmath.org/2612.02289v1}{Sudden freezing and the cost of colouring sparse random graphs}.
Hexagon 2612.02289v1 (2026).

\bibitem{EROAI} OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Computing-the-Random-3-SAT-Threshold-September-27-2026/article.pdf}{Computing the random \(3\)-SAT threshold}.
OpenAI Math Release, 27 September 2026.

\bibitem{ERPSAT} D.~Panchenko.
\href{https://arxiv.org/abs/2611.35973}{The satisfiability threshold for random \(K\)-SAT and the zero-temperature M\'ezard--Parisi formula}.
arXiv:2611.35973 (2026).

\bibitem{ERCS} M.~Campos and W.~Samotij.
\href{https://arxiv.org/abs/2408.06617}{Towards an optimal hypergraph container lemma}.
arXiv:2408.06617v2 (2024, revised version).
\end{thebibliography}
\endgroup
\end{document}